\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks,hypertexnames=false,hyperfootnotes=false,pdftitle={Evolutionarily Stable Strategies in Random Games: Counterexamples to Conjectures of Hart, Rinott and Weiss},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newcommand{\AIsystems}{three AI systems, \mbox{Astra~6.3} (OpenAI), and \mbox{Claude Fable~5.2} and \mbox{Claude Opus~5.6} (Anthropic)}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Poi}{\operatorname{Pois}}
\newcommand{\one}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  

\makeatletter   
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\title{Evolutionarily Stable Strategies in Random Games\\[0.6ex] \large Counterexamples to Conjectures of Hart, Rinott and Weiss}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.1, 28 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check}\\ {\normalsize\url{https://github.com/tatashbar/evolutionarily-stable-strategies-random-games}.}}

\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent How many evolutionarily stable strategies does a large symmetric game with independent random payoffs have? For the class SE of subexponential payoff laws, Hart, Rinott and Weiss (2008, Section 6(c)) predicted a Poisson limit with one mean for all laws. Navon (2016) conjectured that the limiting mean for support size three lies between zero and one third, depending on the law. We prove a Poisson approximation for the counts of every fixed support size throughout SE. The three-point parameter is one third of the probability that the square roots of three independent column maxima form a triangle. The accumulation set of this probability can be any closed subinterval of $[0,1]$, even with positive payoffs. Positive Pareto payoffs refute four of the five predictions. We prove the total-count law for sub-Gaussian negative parts, comparable power tails and families allowing logarithmic left tails. For right tails that are regularly varying of negative index, or eventually equal to $c_+e^{-x^\gamma}$ with $0<\gamma<1$, the total-count law holds whenever $\E[(X^-)^r]<\infty$ for some $r>0$, where $X^-$ is the negative part of a payoff. For these tails the expected number of strategies of sizes four through $B\log n$ tends to zero for any fixed $B$, without a left-tail condition. An exponential bound on stable row assignments excludes supports above $D\sqrt n$ for an absolute constant $D$. A second construction refutes the Hart--Rinott--Weiss conjecture (Section 6(e)) that the expected number of two-point strategies tends to infinity for bounded-support laws whose tail is not log-concave, and yields oscillation in law for two-point counts. The total count for all of SE remains open. The results are not yet peer reviewed.
\end{abstract}


\section{Introduction}\label{sec:intro}

A mixed strategy of a symmetric two-player game is evolutionarily stable if it is a best reply to itself and does strictly better than every other best reply $q$ when the opponent plays $q$. We ask how many evolutionarily stable strategies (ESS) a game with many actions and independent random payoffs has, and how likely it is that there is one. \citet{hrw} study this question. For their class SE of subexponential payoff laws they find the limiting laws of the numbers of ESS with one and with two positive coordinates. In their Section 6(c) they make five predictions, about supports of size three, about fixed larger supports, about the total count and about existence. In Section 6(d) they expect that the expected number of two-point ESS can oscillate, and in Section 6(e) they conjecture that it tends to infinity for bounded-support distributions whose tail is not log-concave. \citet{haigh88} showed that the distribution of the pattern of ESS depends on the payoff law when there are at least three actions. In large games the mean number of two-point ESS is asymptotic to $\tfrac13\log n$ for uniform payoffs \citep[Theorem 2 and its corollary]{haigh88} and, as \citet{haigh90} states without printing the calculation, to $\tfrac12\log\log n$ for exponential payoffs. \citet[p.~170]{haigh89} suggested, without proof, that the number of ESS of each fixed support size is asymptotically Poisson. \citet{navon} proved that the expected number of ESS of each fixed size $k\ge4$ tends to zero for symmetric subexponential payoffs. He conjectured that the limiting three-point mean lies in $[0,1/3]$, depending on the distribution, and that the predicted total count and existence probability are upper bounds. The doubt about a universal limit is therefore his; we give the exact three-point parameter, prove the Poisson approximation and give explicit examples.

Theorem~\ref{th:main} gives a Poisson approximation for all fixed support sizes in the class SE. The means are $1$, $1/2$ and $p_n/3$ for the sizes one, two and three, and zero for larger sizes, where $p_n$ is the probability that the square roots of three independent column maxima form a triangle. For positive Pareto payoffs $p_n$ converges to a limit strictly between zero and one, so four of the five predictions of Section 6(c) fail; the prediction on fixed sizes $k\ge4$ holds (Section~\ref{sec:five}). Theorem~\ref{th:interval} shows that the limiting parameters of one payoff law can fill any closed interval in the possible range. Sections~\ref{sec:test} and~\ref{sec:fixed} give the stability test and the proof for fixed sizes.

The total count also needs bounds on supports that grow with the game. Section~\ref{sec:growing} gives them for light left tails and for two-sided power tails. Section~\ref{sec:assign} proves an exponential bound on stable row assignments (Theorem~\ref{th:polar}), which excludes supports above $D\sqrt n$ for an absolute constant $D$, and uses it for heavier left tails (Theorem~\ref{th:witness}, Propositions~\ref{prop:other} and~\ref{prop:contraction}). Bounds on the support of an ESS for particular payoff laws go back to \citet{haigh89}, after \citet{kingman88}, and to \citet{ks}; see Section~\ref{sec:cover}. Section~\ref{sec:unrestricted} treats right tails that are eventually equal to $c_+e^{-x^\gamma}$ with $0<\gamma<1$ or regularly varying of negative index. It excludes sizes from four to $B\log n$ without a condition on the left tail (Theorem~\ref{th:floor}, Proposition~\ref{prop:weifloor}) and proves the law of the total count when the negative part of a payoff has a finite moment of some positive order (Theorem~\ref{th:sparse}). Section~\ref{sec:block} is independent of the rest and refutes the conjecture of Section 6(e) of \citet{hrw} on bounded support (Theorem~\ref{th:block}). Section~\ref{sec:numerical} reports numerical checks, which are not part of any proof. Section~\ref{sec:prior} compares the results with earlier work. The law of the total count for the full class SE remains open.

\section{The count and its parameter}\label{sec:count}
The game is $(A,A^\top)$, with $n\times n$ matrix $A$ of iid entries of continuous law $F$. Symmetry concerns players' roles. Write $v=p^\top A p$ for a probability vector $p$. Evolutionary stability requires $q^\top A p\le v$ for all probability vectors $q$ and $q^\top A q<p^\top A q$ whenever $q\ne p$ attains equality. Let $S_k$ count such strategies (ESS) with exactly $k$ positive coordinates. Write $S=\sum_{k=1}^n S_k$.

Following \citet{hrw} (HRW), suppose $F$ has interval support with upper endpoint $+\infty$. Write $G=1-F$, $g=-\log G$. Their class SE requires, for independent $X,Y$ of law $F$,
\begin{align}
 \P(X^++Y^+>t)&\sim 2G(t),\tag{SE1}\\
 g(ct)&\le c g(t)+\epsilon .\tag{SE2}
\end{align}
The second condition holds for each $\epsilon>0$ for $t$ sufficiently large and $1<c<c_0(\epsilon)$ for some $c_0>1$. In particular, there is no control on how heavy the negative tail may be.

Let $W_1,W_2,W_3$ be independent maxima of $n$ draws each. Put
\[
 p_n=\P\big(W_i>0\ \forall i,\quad 2\max_i\sqrt{W_i}<\textstyle\sum_i\sqrt{W_i}\big),
 \qquad \lambda_n=3/2+p_n/3 .
\]
The next result distinguishes the approximation with a moving parameter from convergence to a fixed probability law.

\begin{theorem}[Poisson approximation]\label{th:main}
For every $F$ in SE and fixed $d\ge3$, the law of $(S_1,\ldots,S_d)$ has total variation distance $o(1)$ from the product of independent Poisson laws with means
\[
 1,\quad 1/2,\quad p_n/3,\quad 0,\ldots,0.
\]
The differences of corresponding expectations tend to zero.
Moreover $\sum_{k\ge4}\E S_k=o(1)$ under any of the following additional hypotheses.
\begin{enumerate}
\item[(A)] $\E\exp(c(X^-)^2)<\infty$ for some $c>0$. This includes every finite lower endpoint.
\item[(B)] For some $\alpha>0$ and positive constants $c,C$, for all large $t$,
\[
 c t^{-\alpha}\le G(t),\qquad \P(|X|>t)\le C t^{-\alpha}.
\]
\item[(C)] The assumptions of Theorem \ref{th:witness} or Proposition \ref{prop:other} hold, including the variants in Proposition \ref{prop:contraction} and Theorem \ref{th:sparse}.
\end{enumerate}
In each case
\[
 d_{\TV}(\mathcal L(S),\Poi(\lambda_n))\to0,\qquad
 \E S=\lambda_n+o(1),\qquad \P(S>0)=1-e^{-\lambda_n}+o(1).
\]
\end{theorem}
In particular a single limiting law exists under (A), (B) or (C) exactly when $p_n$ converges. The converse follows from the mass at zero. Throughout, $d_{\TV}$ is the supremum over events.

\subsection{The five predictions in HRW, Section 6(c)}\label{sec:five}
For $G(tx)/G(t)\to x^{-\alpha}$ at each $x>0$, $\alpha>0$, take $G(a_n)=1/n$. Then $W_i/a_n$ converge jointly to independent $Z_i$ with $\P(Z_i\le z)=e^{-z^{-\alpha}}$ for $z>0$. There is no boundary mass, so $p_n\to p(\alpha)$, the analogous triangle probability for the $Z_i$. In the next table take positive Pareto payoffs, which are explicit examples in HRW Section 5.1. Write $\lambda(\alpha)=3/2+p(\alpha)/3$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & HRW prediction & Pareto limit\\
\midrule
$S_3$ & $\Poi(1/3)$ & $\Poi(p(\alpha)/3)$\\
$S_1+S_2+S_3$ & $\Poi(11/6)$ & $\Poi(\lambda(\alpha))$\\
$S_k$, fixed $k\ge4$ & $0$ & $0$ even after summing over $k\ge4$\\
$S$ & $\Poi(11/6)$ & $\Poi(\lambda(\alpha))$\\
$\P(S>0)$ & $1-e^{-11/6}$ & $1-e^{-\lambda(\alpha)}$\\
\bottomrule
\end{tabular}
\end{center}
The number of one-point ESS is binomial with parameters $n$ and $1/n$ for every continuous payoff law \citep[Section 3]{haigh88}. HRW proved the two-point conclusion and a Poisson limit for the sum of the two counts. \citet{navon} proved that the expected number of ESS of each fixed size $k\ge4$ tends to zero under symmetric subexponential payoffs. In his Section 5 he also conjectured, from an informal analysis, that the limiting three-point mean lies in $[0,1/3]$, with this interval tight over the choice of distribution, and that $11/6$ and $1-e^{-11/6}$ are upper bounds for the total count parameter and the existence probability. We determine the three-point parameter exactly and show that every value in this interval, and every closed subinterval as a limit set, occurs. We give a direct argument for the full fixed-support statement. Growing supports require separate estimates.

\section{The moving parameter}\label{sec:moving}

\subsection{The triangle probability}
Write $Z_i=E_i^{-1/\alpha}$ with independent unit exponentials. Let $r=1/(2\alpha)$, $h(u)=(u^{-r}+(1-u)^{-r})^{-1/r}$. The first side exceeds the sum of the other two exactly when $E_1<(E_2+E_3)h(E_2/(E_2+E_3))$. The ratio is uniform and independent of the sum, which has density $s e^{-s}$. The three failure events are disjoint up to null boundaries. Thus
\begin{equation}\label{eq:int}
 p(\alpha)=3\int_0^1(1+h(u))^{-2}\,du-2 .
\end{equation}
Moreover, the triangle criterion after division by the largest side is $a^r+b^r>1$ for the ratios $a,b\in(0,1)$ of the smallest exponential to the other two. These ratios have full support on the open unit square. This proves strict increase in $\alpha$ (use a neighborhood of $a=b$ between any two thresholds), continuity by null boundaries, and limits $0,1$ at the two ends. In particular, $0<p(\alpha)<1$ for every finite $\alpha>0$.

For $\alpha=1/2$, $h(u)=u(1-u)$ and elementary integration gives
\[
\frac{p(1/2)}{3}=\frac25+\frac{8}{5\sqrt5}\operatorname{arctanh}(1/\sqrt5)-\frac23
=0.0776604861\ldots .
\]
The existence probability tends to $0.7935424561\ldots$. HRW predicted $0.8401202539\ldots$.

\subsection{A single SE law with no limit}\label{sec:single}
On $x\ge1$ define $G(x)=\exp[-\int_0^{\log x} a(s)\,ds]$ and set $G=1$ below 1. On successive intervals $[j^2,(j+1)^2)$ for $j=0,1,\ldots$, take $a=1$ for even $j$ and $a=2$ for odd $j$. Since $g(cx)-g(x)\le2\log c$, (SE2) holds. For fixed $H>0$, $G(t-H)/G(t)\to1$ and $G(t/2)\le4G(t)$. If $X+Y>t$, either one exceeds $t-H$ or both exceed $H$ with at least one above $t/2$. This bounds the probability by $2G(t-H)+2G(H)G(t/2)$. Letting $H\to\infty$ and using the maximum for a lower bound proves (SE1).

Take $x_j$ whose logarithm is the midpoint of block $j$ and $n_j=\lfloor 1/G(x_j)\rfloor$. For fixed $z>0$, eventually $x_j z$ lies in the same block as $x_j$ on the log scale, so $n_j G(x_jz)\to z^{-a}$ along each parity. Thus $S$ has two different subsequential Poisson limits with means approximately $1.67914068$ and $1.78855456$. This excludes even a distribution-specific constant limit throughout SE.

\subsection{A case in which the predicted constant survives}
If $G(tx)/G(t)\to0$ for every $x>1$, maxima divided by $a_n$ converge to one in probability by the maximum distribution and the reverse ratio for $x<1$. Hence $p_n\to1$. This includes the positive lognormal and stretched exponential examples of HRW. For these positive laws all five predictions hold by (A).

\subsection{Exactly which sets of limiting parameters are possible?}
\begin{theorem}[Sets of limiting parameters]\label{th:interval}
For every SE law the set of subsequential limits of $\lambda_n$ is a nonempty closed interval in $[3/2,11/6]$, possibly a single point. Every such interval occurs for one continuous SE distribution supported on $[1,\infty)$. For that distribution the subsequential laws of $S$ are exactly the Poisson laws with means in the prescribed interval. The corresponding limits of the existence probability are its image under $\lambda\mapsto1-e^{-\lambda}$.
\end{theorem}
\begin{proof}
Couple the three maxima at successive sample sizes by adding one observation to each column. The probability of any change is at most $3/(n+1)$ by exchangeability, so $|p_{n+1}-p_n|\to0$. The accumulation set of a bounded real sequence with vanishing increments is the interval between its liminf and limsup, by first crossings.

Extend $p(\alpha)$ continuously by $p(0)=0$ and $p(\infty)=1$. Choose $0\le a\le b\le\infty$ so that the requested endpoints are $3/2+p(a)/3$ and $3/2+p(b)/3$. On the log scale $s\ge0$ take successive blocks $[j^4,(j+1)^4)$, $j\ge1$, using slope $a$ on odd blocks and $b$ on even blocks, each clipped into $[1/j,j]$. Use slope one on $[0,1)$. Write $H(s)$ for the integral of this positive piecewise constant slope from zero and define $G(t)=\exp[-H(\log t)]$ for $t\ge1$.

For large $s$, $H(s)\ge c s^{3/4}$ by integrating the lower slope bound, while slopes on $[s-1,s+1]$ are at most $C s^{1/4}$. Thus $H(s+h)-H(s)\le h H(s)$ for $0<h<1$, proving (SE2). Also
\[
 \frac{G(t-\sqrt t)}{G(t)}\to1,\qquad
 \frac{G(t/2)G(\sqrt t)}{G(t)}
 \le \exp\{C(\log t)^{1/4}-c'(\log t)^{3/4}\}\to0 .
\]
The preceding sum bound with cutoff $\sqrt t$ gives (SE1).

Take sample sizes $\lfloor\exp(H(s_j))\rfloor$ at block midpoints $s_j$. For the three independent maxima, the variables $g(W_i)-\log n$ converge jointly to iid standard Gumbels, by the exponential survival transform. Each midpoint is a diverging distance in hazard units from both block ends, since block length is at least $4j^3$ and slope at least $1/j$.

With probability tending to one all three log marks are thus in the midpoint block, so the log ratios are the hazard differences divided by its slope. For a finite positive limiting slope $d$, exponentiating the limiting Gumbels divided by $d$ gives independent Fr\'echet marks of index $d$. At slope tending to zero, the largest mark divided by the second largest diverges in probability by the continuous limiting gap. At slope tending to infinity, the ratios tend to one. Thus $p(a),p(b)$ are attained along the two subsequences.

To exclude overshoot, order the three hazard values and let $D_1,D_2$ be the gaps from the largest to the two others. When the slopes between the log marks are bounded below by $u>0$ and above by $v<\infty$, the sum of the ratios of the two smaller square roots to the largest lies between
\[
 \exp[-D_1/(2u)]+\exp[-D_2/(2u)]
 \quad\text{and}\quad
 \exp[-D_1/(2v)]+\exp[-D_2/(2v)] .
\]
Use either bound individually if only one is available. For any finite $0<u<a$ or $b<v<\infty$ the respective slope bound holds eventually at large arguments and all three marks diverge in probability. Taking the Gumbel limit and using absence of ties at one gives the corresponding probability bounds $p(u)$ and $p(v)$. Pass to the endpoints by continuity, using the trivial bounds at $a=0$ or $b=\infty$. This also covers degenerate intervals at zero or one for $p_n$. Theorem \ref{th:main}(A) completes the proof.
\end{proof}

\subsection{Implication for the existence question}
One positive payoff distribution can therefore give every limiting existence probability in
\[
 [1-e^{-3/2},\,1-e^{-11/6}]=[0.7768698\ldots,\,0.8401202\ldots]
\]
along different sequences of game sizes. The upper endpoint is the HRW prediction. No game-dependent change of the payoff law is used. The interval theorem concerns the actual total count whenever the moving approximation applies. For arbitrary negative tails it describes the parameter of the count on bounded supports, including the combined count through size three.

\section{The stability test on a fixed support}\label{sec:test}
On a support $I$ of size $k$, let $B=A_{I,I}$ and denote the restricted probability vector again by $p$. The conditions
\begin{equation}\label{eq:ess}
 Bp=v\one,\qquad A_{i,I}p\le v\ (i\notin I),\qquad
 x^\top Bx<0\quad(0\ne x\in H_k),\qquad H_k=\{x:\one^\top x=0\}
\end{equation}
are necessary. Indeed, every supported action is a best reply and both signs of a sufficiently small tangent displacement are feasible. They are sufficient when outside inequalities are strict, since every tying mutant then lives on $I$. There is at most one ESS per support. Two solutions of the equal-payoff equations with unit sum would have a difference $x\in H_k$ with $x^\top Bx=0$.

\begin{lemma}[Weighted permutations]\label{lem:perm}
Let $D$ have a single positive entry per row and column, all other entries zero, and independent atomless positive weights. For $k=1$ the tangent test is vacuous. For $k=2$ it holds precisely for a transposition. For $k=3$ it holds precisely for a three-cycle with weights $a,b,c$ satisfying
\[
 (a-b-c)^2<4bc.
\]
For $k\ge4$ there is almost surely a strictly positive tangent direction. In all cases of failure, a strictly positive direction exists almost surely.
\end{lemma}
\begin{proof}
A fixed point $i$ when $k>1$ gives a positive direction $e_i-e_j$. A transposition on two points gives the negative of the sum of its weights on this direction. If there are two or more cycles, take a nonzero vector constant on each cycle with coordinate sum zero. Its quadratic form is positive. For a three-cycle, number the edges $12,23,31$ and put $x=(s,t,-s-t)$. The form is
\[
 -c s^2+(a-b-c)st-b t^2 .
\]
The determinant test gives the stated condition, equivalent to strict triangle inequalities for $\sqrt a,\sqrt b,\sqrt c$. Equality is null. For a single cycle of length at least four, pick nonadjacent $i,j$. For $x=e_i-e_j$, $x^\top D x=0$. If the tangent form were negative semidefinite, polarization would give $(D+D^\top)x$ constant. Its $i$ coordinate is zero, whereas a neighbor of $i$ has a nonzero coordinate almost surely, even if it is also a neighbor of $j$.
\end{proof}

\paragraph{Interpretation.}
A cycle identifies the actions that do best against each of the pure actions in the support. Equalizing the resident payoffs is possible for any positive cycle weights. A three-cycle with one excessively large weight still permits invasion by a nearby mixture. This is the source of the missing probability factor in the predicted parameter.

\paragraph{Prior geometry.}
\citet[p.~611]{hss} already identified the square-root triangle criterion in their three-hypercycle Lyapunov analysis. The same page also contains the corresponding negative statement for the four-hypercycle. The issue here is how to use it for random extreme entries, with perturbations and no assumption of a common scale. \citet{pei} connect best-reply cycles and Nash equilibria under fat tails. \citet{karelas} study random best-response cycles. A Nash equilibrium need not be evolutionarily stable.

\section{All fixed sizes under the full SE hypotheses}\label{sec:fixed}
For each column $j$ draw an arrow $j\mapsto\arg\max_i A_{ij}$ and mark it with the column maximum. Count loops, two-cycles and three-cycles as $C_1,C_2,C_3$, retaining a three-cycle only if all its marks are positive and their square roots form a triangle. Set $C_k=0$ for $k\ge4$.

\subsection{Tail estimates}
We record details used again for growing supports. Condition (SE1) implies $G(t-b)/G(t)\to1$ for fixed $b>0$. Indeed the event $t-b<X\le t,\ b<Y\le t$ is disjoint from $\{\max(X,Y)>t\}$ and contributes only $o(G(t))$ to (SE1). Iterating the fixed-shift bound gives $g(t)=o(t)$. For fixed $r$,
\[
 \P(X_1^++\cdots+X_r^+>t)\sim rG(t).
\]
Here and below $X_i$ are iid with law $F$. For clarity, in the convolution of the preceding sum with $Y^+$, integrate over $Y^+\le t-H$ using the inductive upper ratio $(r-1+\epsilon)G(t-Y^+)$ for large $H$. The integral of $G(t-Y^+)$ on that range is at most $(1+o(1))G(t)$ by (SE1), subtracting $\P(Y>t)$. The remainder is at most $G(t-H)$. The maximum gives the lower bound. In particular a row whose sum of positive parts exceeds $t$ has, up to probability $o_H(1)G(t)$, a cell above $t$ with all other entries in $[-H,H]$. Here $o_H(1)$ denotes a bound tending to zero as $H\to\infty$ after a limsup in $t$. This follows by subtracting the $r$ disjoint good events.

Let $G(t)=L/n$ for fixed $L>0$. Then $\log n=o(t)$. For every fixed $D>0$ and $0<\eta<L$, uniformly over $x$ with $\eta/n\le G(x)\le 2L/n$,
\begin{equation}\label{eq:gap}
 n\{G(x(1-D/t))-G(x(1+D/t))\}=o(1).
\end{equation}
Indeed apply (SE2) from the lower endpoint to the upper one. The increment in $g$ is at most $O(D/t)\log(n/\eta)+\epsilon$, and $\epsilon$ is arbitrary. This also bounds the probability for a maximum of at most $n$ draws to lie in the interval. If a deterministic relative interval of width $O(1/t)$ merely intersects this quantile band, enlarge it around an intersection point and use the same argument.

\begin{lemma}[Fixed support sizes]\label{lem:fixed}
For each fixed $k$, the expected number of $k$-sets on which the ESS and retained-cycle indicators differ tends to zero.
\end{lemma}
\begin{proof}
Fix $I$ of size $k$. In the outside rows take the maximum in column $j\in I$ among rows whose other $k-1$ entries in $I$ are nonnegative, including zero as a fallback. Let $m$ be the minimum of these maxima. For $s>0$,
\[
 \P(m<s)\le k\exp[-(n-k)\P(X\ge0)^{k-1}G(s)] .
\]
This gives uniformly bounded moments of every fixed order for $nG(m)$, including the fallback case. At an ESS with $m>0$, $v\ge m\max_j p_j$, hence every internal row has sum of positive parts at least $m$. A retained cycle also satisfies the row condition. For $m=0$ the condition is automatic. Write $\mathcal W$ for this necessary event. Conditional on outside rows, $n^k\P(\mathcal W\mid\mathrm{outside})\le B_k[nG(m)]^k$ by the fixed-sum bound with a larger constant at small arguments. In particular, outside events of vanishing probability can be discarded in $n^k$-weighted mass, by Cauchy--Schwarz. The same holds in iterated limits for events with probabilities tending to zero there.

First discard $m<t$ by taking $L$ large. Discard also $t\le m\le t+3kH$ at fixed $L,H$ as $n\to\infty$, by a union bound over $k(n-k)$ cells and the fixed-shift property. Now each internal row has sum of positive parts above $t$. Require each such row to contain one cell above $t$ and all other cells bounded in absolute value by $H$. The weighted cost of failure is $o_H(1)$ at fixed $L$ by row independence and the tail estimates. Impose this same property on every outside row of sum of positive parts above $t$, by the outside transfer and the union bound.

For the remaining argument we may integrate under the simpler condition that each internal row has a designated cell above $t$ and all other entries bounded by $H$. There are $k^k$ designations, each with probability at most $(L/n)^k$. We only bound intersections with the earlier restrictions, without conditioning on them. Given the designation event alone the designated values are independent draws above $t$, independent of the unconditioned outside sample. Discard any designated value or outside column maximum with tail below $\eta/n$ at conditional cost $O_k(\eta+\eta/L)$. All relevant maxima are now in the band of \eqref{eq:gap}. Exclude any other entry within a factor $1+D/t$ of a column winner for any fixed $D=D(k,H)$. For each pair of outside entries, the probability that one is in the band and the other this close is $O(L/n)o(1/n)$ by \eqref{eq:gap}. For one or two designated cells use the same estimate divided by $(L/n)$ or $(L/n)^2$, respectively. Summing these bounds costs $o(1)$.

At an ESS let $w_j$ denote the full column maxima. Since the row attaining $w_j$ has bounded other entries, $p_jw_j\le v+H$. For each internal designated value $u$ in column $j$, $p_j u\ge v-H$. As $v\ge t/k$, choosing $D$ sufficiently large forces $u=w_j$. Thus the designations must form a permutation.

Conversely suppose the internal winners form a permutation. Put $B=P\,\mathrm{diag}(w_j)+E$ with permutation matrix $P$ and entries of $E$ bounded by $H$. The matrix $B\,\mathrm{diag}(1/w_j)$ tends uniformly to $P$ for fixed $H$ as $t\to\infty$. Normalizing $B^{-1}\one$ gives a positive equalizing mixture with $|p_jw_j-v|\le H$. Since $\min_j w_j\ge m>t+3kH$ and $\max_jp_j\ge 1/k$, we have $v\ge (\min_j w_j)\max_j p_j-H>t\max_j p_j$. A tying or beating outsider must have sum of positive parts above $t$, so has one large entry, and by the same comparison would have to be a column winner. This is impossible.

We detail robustness of the tangent test. A fixed point on a nonsingleton support and multiple cycles give strictly positive tests of order at least $t$ by Lemma \ref{lem:perm}. A two-cycle gives strict negativity. On a single cycle of length at least four take four consecutive labels and $x=e_1-e_3$, $y=e_2-e_4$. Both diagonal quadratic values are $O(H)$. Negativity requires $|x^\top(B+B^\top)y|=O(H)$ by the two-dimensional determinant inequality. This constrains the alternating sum of three consecutive marks (four if the cycle closes) to an interval of width $O(H)$ about zero. Conditional on the other designated entries this costs $o(1)$ by \eqref{eq:gap}, since all marks exceed $t$.

For a three-cycle order the weights $a\ge b\ge c$. The unperturbed binary quadratic in Lemma \ref{lem:perm} has diagonal coefficients at most $-t$. The determinant sign can change only when
\[
 |(a-b-c)^2-4bc|\le C H a
\]
for an absolute $C$. This forces $a\le 8b$ for large $t$. The distance to the lower root $(\sqrt b-\sqrt c)^2$ is at least $\sqrt{bc}$, so the relative distance to the upper root is $O(H/t)$. Condition on two designated values for each possible ordering and apply \eqref{eq:gap} to the third. Again the exceptional cost vanishes. These comparisons require no common scale for the marks.

All discarded weighted probabilities can be made arbitrarily small by first choosing $L$ large, then $H$ large, then $\eta$ small, and finally $n$ sufficiently large. In applying the gap estimate to a designated value its truncation divides the unconditioned interval bound by $L/n$, leaving $o(1)$. Multiplying the resulting $o(n^{-k})$ discrepancy by $\binom nk$ proves the claim.
\end{proof}

\subsection{Counting the cycles}
Column winners are independent uniform labels, independent of the marks. For fixed nonnegative $r_1,r_2,r_3$, with $d=r_1+2r_2+3r_3$, the joint falling factorial moment is
\[
 \E\prod_{j=1}^3(C_j)_{r_j}
 =\frac{(n)_d}{n^d}\,2^{-r_2}(p_n/3)^{r_3}.
\]
Distinct simultaneous cycles must be disjoint. Ordering their vertices overcounts each cycle by its length. By the method of factorial moments, along any subsequence where $p_n$ converges the bounded factorial moments give independent Poisson limits by expansion of the generating function about one, dominated by the exponential series. On a countable lattice convergence to this probability law gives total variation convergence.

As $p_n\in[0,1]$, subsequence extraction yields the moving-parameter statement along the entire sequence. The factorial moments of order one give the corresponding means. Lemma \ref{lem:fixed} transfers both conclusions to the fixed-size ESS counts.

\subsection{Slowly varying tails}
At the other extreme, if $G$ is slowly varying, then $p_n\to0$. Such laws belong to SE (HRW Section 5.1, regular variation with $\alpha=0$). Indeed for $x$ with $G(x)\le L/n$ the interval $[x,4x]$ has mass $o(1/n)$ uniformly for fixed $L$, by slow variation, so a maximum falls in such an interval with probability at most $n\,o(1/n)=o(1)$. Each of the three maxima has tail quantile at most $L/n$ except with probability at most $e^{-L}$. For a triangle, the largest and second largest marks must be within factor four. Condition on one as a possible second largest and sum over the six orders, using independence, then send $L$ to infinity. This gives total-count parameter $3/2$ under (A).

\section{Growing supports}\label{sec:growing}

\subsection{A restriction on large stable supports}\label{sec:rank}
For an internal $k\times k$ matrix $B$, let $\mathcal N_k$ be strict negativity on $H_k$ as in \eqref{eq:ess}. The next estimate separates rare diagonal configurations from an event determined entirely by off-diagonal entries. This distinction will let us impose high-payoff conditions on all rows.

\begin{lemma}[Rank restriction]\label{lem:rank}
For each fixed $\delta\in(0,1)$ there are constants $c,b>0$ and an off-diagonal event $D_k$ such that for all sufficiently large $k$,
\[
 \mathcal N_k\ \subset\
 \{\#\{i:B_{ii}< -b\sqrt k\}\ge (1-\delta)k\}\ \cup\ D_k .
\]
Even if up to $\rho k^2$ off-diagonal entries are assigned arbitrary values in advance, the other entries being iid, $\P(D_k)\le e^{-ck^2}$ for some sufficiently small fixed $\rho>0$.
\end{lemma}
\begin{proof}
Call a vertex mild when $B_{ii}\ge-b\sqrt k$. Write $R=(B+B^\top)/2$. Except at cost $\exp(-c_1 k^2)$, fewer than $\delta^2 k^2/100$ unordered pairs have $|R_{ij}|>H$, for a sufficiently large constant $H$. Indeed the unassigned pairs are independent and we can take $\rho$ much smaller than $\delta^2/100$. If at least $\delta k$ vertices are mild, one of them, $a$, has a set $J$ of $m=\lfloor\delta k/2\rfloor$ other mild neighbors with $|R_{ia}|\le H$. Negativity implies that
\[
 Q_{ij}=-(e_i-e_a)^\top R(e_j-e_a),\quad i,j\in J,
\]
is positive semidefinite with trace at most $2m(H+b\sqrt k)$.

Keeping the largest $r=\lfloor\gamma m\rfloor$ eigenvalues gives a rank-$r$ matrix with squared Frobenius error at most $(\mathrm{tr}\,Q)^2/r$, since each discarded eigenvalue is at most $\mathrm{tr}(Q)/r$. The difference of $-Q$ and $R_{J,J}$ has rank at most two. Thus the latter matrix admits a rank-$(r+2)$ approximation with squared error at most
\[
 4m^2(H+b\sqrt k)^2/r.
\]
This is at most $\xi m^2$ for any fixed $\xi>0$ by first fixing $\gamma>0$, then taking $b$ small and $k$ large.

Here are the probability details. Let $z$ be a median of an unassigned $R_{ij}$. For any fixed $J$ at least $0.45m^2$ unordered pairs remain unassigned for small enough $\rho$ and large $k$. Their signs about $z$ are independent fair bits. Choose $h>0$ so that $\P(|R_{ij}-z|\le h)<0.001$ for such entries. Except with probability $e^{-\Omega(m^2)}$, at most $0.01m^2$ are this close. Take $\xi<0.01h^2$. The signs of the approximant about $z$ must then disagree on at most $0.02m^2$ pairs, counting zero signs as errors.

The number of possible sign arrays is at most $(C/\gamma)^{C\gamma m^2}$ for an absolute constant $C$. Indeed factor a rank-$(r+2)$ matrix as $UV^\top$ and apply the degree-two sign bound of \citet[Section 3]{warren} to the at most $m^2$ polynomials $(UV^\top)_{ij}-z$ in $2m(r+2)$ variables, fewer than the number of polynomials for small $\gamma$ and large $m$. We can perturb the factors generically to avoid any zero comparison while retaining every strict sign, so counting only strict patterns suffices. For each array a binomial tail bounds the probability of the required agreement by $e^{-c_2m^2}$ for an absolute $c_2>0$. Fix $\gamma$ sufficiently small to absorb the array count. Union over at most $2^k$ sets $J$. Defining $D_k$ by the excess of large pairs or by the existence of such an off-diagonal approximation proves the assertion. All constants can be chosen before any prescribed cells are set.
\end{proof}

\paragraph{A useful distinction.}
For a light left tail the diagonal alternative is itself exponentially unlikely in $k^2$. With heavier left tails, forcing negative diagonals still has a cost. To retain this cost under the requirement that every resident receive a high payoff, we use monotonicity. If independent rows must separately satisfy increasing events, requiring specified diagonal entries to be below a given threshold costs at most the product of their original lower-tail probabilities times the probability of the row events. This follows by conditioning on the specified entries and comparing a nondecreasing function with its mean on a lower interval.

\subsection{A light left tail}\label{sec:light}
\begin{proposition}[Light left tail]\label{prop:light}
For SE laws satisfying (A), $\sum_{k=4}^n\E S_k\to0$.
\end{proposition}
\begin{proof}
Fix $\delta=1/2$ in Lemma \ref{lem:rank}. Under (A), the diagonal alternative has probability $\le e^{-c_3 k^2}$ by a union bound and the exponential moment. This and the lemma alone suffice when $k>n/2$, even summing over $2^n$ supports.

For smaller $k$ take $B_0>0$ and let $m$ be the nonnegative outside maximum in the proof of Lemma \ref{lem:fixed}, minimized over columns, now with the other $k-1$ entries required to exceed $-B_0$ and with the maximum in each column clipped below at zero. Put $q=\P(X\ge-B_0)$. With $U=G(m)$,
\[
 \P(U>u)\le k e^{-(n-k)q^{k-1}u},\qquad
 \E U^k\le k k!\,[(n-k)q^{k-1}]^{-k}.
\]
This follows by testing $G^{-1}(u)$ for $u<G(0)$ and using zero probability above that range. At an ESS every internal row has sum of positive parts at least $m-kB_0$, since $v\ge m\max p_j-B_0$ when $m>0$.

We use the following elementary Kesten bound. If $Y\ge0$ has survival function $\overline H$ equal to a positive constant times $G$ eventually, and is obtained from $X^+$ by clipping or reweighting at a fixed threshold with constant weight above that threshold, then for any $\epsilon>0$
\[
 \P(Y_1+\cdots+Y_k\ge t)\le C_\epsilon e^{\epsilon k}G(t),\qquad t\in\R.
\]
Here only bounded weights and a bounded lower clipping level are needed. To verify (SE1) for $Y$, split the convolution according as one variable lies below a fixed large level $R$ or both lie above it. The latter part with both at most $t$ is $o(G(t))$ by (SE1) and proportionality of the upper laws. The former part with both at most $t$ is bounded by twice the tail mass between $t-R$ and $t$. Now let $a_k$ be the supremum tail ratio for the $k$-fold sum relative to $\overline H$. In the last-variable convolution integrate up to $t-R$, using $a_k$ times the two-variable integral there, at most $(1+\epsilon)\overline H(t)$ for all large $t$ by subtracting $\P(Y>t)$. The remaining part costs $\overline H(t-R)$ and bounded $t$ costs a constant. Thus $a_{k+1}\le(1+\epsilon)a_k+C$, proving the bound (with strict tails first, then by continuity of $G$).

Choose a high fixed level $H>0$ and expose only the cells $X>H$ and their values. Write $Y=\max(H,X)$, so the necessary row events $\sum_j Y_{ij}\ge m-kB_0$ depend only on these data. By the fixed-shift property, for every $\epsilon>0$ a constant $C$ satisfies $G(m-kB_0)\le C e^{\epsilon k}G(m)$, by iteration. Thus the conditional cost given outside rows of all these events is at most
\begin{equation}\label{eq:kest}
 (C_\epsilon e^{2\epsilon k} U)^k.
\end{equation}

We justify paying an additional $e^{-c_4 k^2}$ for negativity with $c_4$ independent of $B_0,\epsilon$.
\begin{enumerate}
\item The diagonal alternative has this cost by monotonicity, since the necessary row events are increasing.
\item If at most $\rho k^2$ cells were exposed, apply Lemma \ref{lem:rank} to $D_k$. Conditioning the rest to be $\le H$ multiplies the bound by at most $F(H)^{-k^2}$. Take $H$ so large that at least half the original exponent remains.
\item More than $\rho k^2$ exposed cells can be charged directly against the row bound. Weight each cell by $\exp(\one_{\{X>H\}})$, normalizing by $M=1+(e-1)G(H)$. Under this product law the Kesten bound still holds for $Y$. Hence the dense exposure event together with the row events costs at most \eqref{eq:kest} with an adjusted constant, times $\exp[(\log M-\rho)k^2]$. Take $\log M<\rho/2$.
\end{enumerate}
Consequently, multiplying by $\binom nk\le n^k/k!$ and integrating $U^k$ gives
\[
 \E S_k\le k(2C_\epsilon)^k
 \exp\{(-c_4+2\epsilon+|\log q|)k^2\}
\]
for large $k\le n/2$, with a harmless reduction in $c_4$ for the three terms. First take $B_0$ large, then $\epsilon$ small. This bound is summable in $k$. Each fixed term for $k\ge4$ tends to zero by Lemma \ref{lem:fixed}, proving the proposition.
\end{proof}
\noindent The clipping in this argument is only an upper bound on positive row sums. It does not transform the game or assert invariance of stability under a nonlinear payoff change.

\subsection{Two-sided power bounds}\label{sec:power}
\begin{proposition}[Two-sided power bounds]\label{prop:power}
For SE laws satisfying (B), $\sum_{k=4}^n\E S_k\to0$.
\end{proposition}
\begin{proof}
Write $X$ for the entry after centering by its mean when $\alpha>1$, leaving it unchanged otherwise. This constant shift preserves \eqref{eq:ess} and (B). When $\alpha>1$, choose $1<r<\min(2,\alpha)$ sufficiently close to the upper endpoint so that
\[
 \beta+\theta<\alpha/2,\qquad
 \beta=\alpha/r-1,\qquad\theta=1-1/r .
\]
This is possible since $(\alpha-1)/\min(2,\alpha)<\alpha/2$. When $\alpha\le1$ take $r=\alpha$, $\beta=\theta=0$.

Rescale the candidate mixture to $u\ge0$ with $\sum u_j^r=1$ and denote its common score by $s$. Choose an upper grid vector $z$ as follows. For $r>1$ round $u_j$ up to a multiple of $1/k$, and set $l_j=(z_j-1/k)^+$. For $r\le1$ round $u_j^r$ up to a multiple of $1/k$ and take the $r$th root, setting $l_j=0$. In both cases $\sum z_j^r\le C_r$. There are at most $(C k^\theta)^k$ choices by counting nonnegative integer vectors of sum at most $k^{1+\theta}+k$. For each row define the increasing upper score
\[
 V_z=\sum_j(z_j X_j^+-l_j X_j^-)\ \ge \sum_j u_j X_j .
\]
Put $L_k=C_0\log(2k)$ with $C_0$ large. For $t\ge L_k$ we claim, uniformly in the mixture,
\begin{align}
 \P(V_z\ge t)&\le C\log(2k)t^{-\alpha},\label{eq:rowupper}\\
 \P\left(\sum_j u_jX_j>t\right)&\ge c k^{-\beta}t^{-\alpha}.\label{eq:rowlower}
\end{align}

For $r\le1$, $\sum z_j^\alpha$ is bounded. Use a union bound above $t$ for individual terms of $V_z$, budget $t/(2k)$ per term, and integrate the tail over $[t/(2k),t]$ for the expected excess over that budget after truncation at $t$. Markov's inequality gives \eqref{eq:rowupper}, including the logarithm at $\alpha=1$. For $\alpha<1$, integrating $y^{-\alpha}$ up to $t$ gives the sharper $C_\alpha t^{-\alpha}$ without the logarithm. Both estimates also hold for $\sum u_j|X_j|$.

For $r>1$ the expectations of the terms of $V_z$ sum to at most $\E X^+$, since $\sum(z_j-l_j)\le1$. After centering the terms $Y_j$, $\sum\E|Y_j|^r\le C$ and $\sum\P(|Y_j|>y)\le C y^{-\alpha}$ for $y\ge1$ by (B) and $\sum z_j^\alpha\le C$. To bound $\P(\sum Y_j\ge t/2)$, cut at $y=t/A$ for a fixed large $A$. The cost of any $|Y_j|>y$ is $O_A(t^{-\alpha})$. For $Y'_j=Y_j\one_{\{|Y_j|\le y\}}$, the sum of absolute means is at most $Cy^{1-r}$ and the sum of second moments at most $Cy^{2-r}$. With $h=(r/2)\log(y)/y$ the inequality $e^x\le1+x+x^2e^{|x|}$ gives
\[
 \sum_j\log \E e^{hY'_j}\le Ch y^{1-r}+Ch^2e^{hy}y^{2-r}=o(1).
\]
Thus the remaining probability is $O(y^{-Ar/4})$, proving \eqref{eq:rowupper} by choosing $A$ large. The same bounds hold for either sign of the centered sum with weights $u_j$ and for subsets of terms.

For \eqref{eq:rowlower}, the preceding bounds imply that the sum omitting any one term is above $-t$ with probability at least $3/4$ for $C_0$ large. Require the omitted term to exceed $2t$. The sum of the individual jump probabilities lies between constant multiples of $t^{-\alpha}\sum u_j^\alpha$, and it is small for large $C_0$. The total cost of double counting is at most half the square of that sum by independence. Finally $\sum u_j^\alpha\ge k^{-\beta}$ by convexity. This proves both estimates.

\paragraph{Combining the score estimates with stability.}
For $s\le 2L_k$, bound the internal probability by $\P(\mathcal N_k)$. For $s>2L_k$ use dyadic intervals $t<s\le2t$ starting at $t=2L_k$. Given the internal matrix, there is at most one candidate on this support by \eqref{eq:ess}. Thus in either case the conditional probability of excluding all outside invaders is at most
\[
 \exp[-c(n-k)k^{-\beta}t^{-\alpha}],
\]
where $t=L_k$ in the low case. There is no search over outside rows in selecting the mixture.

For any fixed small $\epsilon>0$, Lemma \ref{lem:rank} gives the internal bound, for each grid vector in a high interval,
\[
 \P(\mathcal N_k,\ V_z\ge t\ \text{in all rows})
 \ \le\ k^{-(\alpha/2-\epsilon)k}(C\log(2k)t^{-\alpha})^k.
\]
Indeed choose $\delta$ with $\delta\alpha/2<\epsilon/2$. The diagonal alternative costs at most $2^k(C k^{-\alpha/2})^{(1-\delta)k}$ times the probability of the increasing row events. For $D_k$, each row needs some $X_j\ge t/(Ck)$ since $z_j$ is bounded. Choose one witness per row in at most $k^k$ ways. Given these $k$ entries the exceptional probability is still at most $e^{-ck^2}$ by Lemma \ref{lem:rank}. The witnesses cost at most $(Ck^\alpha t^{-\alpha})^k$, so this term is absorbed for large $k$. In the low case $\P(\mathcal N_k)\le k^{-(\alpha/2-\epsilon)k}$ by the same lemma without row events. This bound alone suffices for all $k>n/2$.

For $k\le n/2$ sum the high intervals, using
\[
 \sum_{t=2^jL_k,\ j\ge1} t^{-\alpha k}e^{-c n k^{-\beta}t^{-\alpha}}
 \le (C k^{1+\beta}/n)^k .
\]
Indeed the rescaled arguments $y=cnk^{-\beta}t^{-\alpha}$ are geometric. Sum $y^ke^{-y}$ below one by a geometric bound, and above one use $y^ke^{-y/2}\le (2k/e)^k$ with the summable $e^{-y/2}$. For the low interval use $e^{-y}\le(k/e)^ky^{-k}$ at $t=L_k$. Multiplying by the grid count and $\binom nk\le(en/k)^k$ gives
\[
 \E S_k\le
 \left[C(1+L_k)^{\alpha+1}k^{\theta+\beta-\alpha/2+\epsilon}\right]^k .
\]
Choose $\epsilon$ strictly below the exponent gap. This is summable, completing the proof with Lemma \ref{lem:fixed}.
\end{proof}
\begin{proof}[Conclusion of Theorem \ref{th:main} under (A) and (B)]
Under either hypothesis the expected number of discrepancies with the retained-cycle model tends to zero, including all growing supports. The probability of any discrepancy is bounded by that expectation. Summing the independent limiting Poisson variables gives the stated moving-parameter approximation.
\end{proof}

\subsection{Extension to regularly varying tails}\label{sec:regvar}
The same total-count conclusion holds if $G$ is regularly varying with index $-\alpha<0$ and $\P(X<-t)=O(G(t))$. Such a law, with interval support, belongs to SE, by the argument given for Proposition \ref{prop:other}. Here are the changes needed to allow a slowly varying factor. Center as before for $\alpha>1$. For $0<a<\alpha<b$ arbitrarily close to $\alpha$, we have
\[
 c u^{-b}\le G(ut)/G(t)\le C u^{-a}\qquad(u\ge1,\ t\ge t_0).
\]
Iterate the tail bounds for doubling and interpolate by monotonicity. A constant shift preserves the estimates. For $\alpha>1$ use $1<r<\min(2,a)$ near $\min(2,\alpha)$, with $\theta=1-1/r$. Otherwise choose $0<r<a$ close to $\alpha$ and $\theta=0$. Take $\beta=b/r-1$ and choose the exponents so $\theta+\beta<a/2$. The same grids apply, with $\sum z_j^r$ bounded. In all cases $\E|X|^r<\infty$.

Replace $t^{-\alpha}$ by $G(t)$ in both score bounds and omit the logarithm in the upper bound. For $r>1$ the single jump probability after centering the terms is $O(G(t))$ in sum since $\sum z_j^a$ is bounded. The exponential estimate still works with $Ar/4>b$. For $r<1$ apply the same cutoff to $Y_j=z_jX_j^+$ without centering. The truncated first moment sum is $\le Cy^{1-r}$ by the $r$th moments, and the same second moment and exponential bounds apply. Omitted absolute sums for $r<1$ have bounded $r$th moment by subadditivity. For the lower estimate the jump sum is at least $cG(t)\sum u_j^b\ge cG(t)k^{-\beta}$ and at most $CG(t)$. Thus both estimates hold starting at a sufficiently large constant.

The diagonal cost now has exponent $a/2$ in place of $\alpha/2$. Each witness probability is at most $C k^b G(t)$ by the ratio bounds, also for $t/(Ck)<t_0$ since $G(t)\ge c t^{-b}$. This polynomial loss is absorbed by $e^{-ck^2}$ as before. Finally the dyadic argument applies with $G(t)$ since $G(2t)/G(t)\to2^{-\alpha}$, so the grid of rescaled arguments decreases at least geometrically. The strict gap $\theta+\beta<a/2$ again yields a summable bound.

This covers the symmetric Cauchy law and power tails with comparable logarithmic corrections. It does not impose existence of the mean when $\alpha\le1$.

\section{Stable assignments and unbounded negative payoffs}\label{sec:assign}
The previous estimates bound the probability of tangent negativity before or during a search over mixtures. We now give a deterministic bound that survives \emph{any} conditioning invariant under permutations of the internal rows. It also excludes very large supports for every law.

\begin{theorem}[Stable row assignments]\label{th:polar}
There is an absolute $C$ such that for any real $k\times k$ matrix $U$ there are at most $C^k$ permutation matrices $P$ for which $x^\top P U x>0$ for every nonzero real $x$. Consequently for any $B$ there are at most $C^k$ row assignments making $P B$ strictly negative on $H_k$. Exponential order is necessary in both statements.
\end{theorem}
\begin{proof}
Let $f(k)$ be the maximum count for the first statement, with $f(0)=1$. If any assignment works then $U$ is nonsingular. Write $U=V D$ with $V$ orthogonal and $D$ symmetric positive definite. For a successful $P$, write $W=PV$. If $Wz=\lambda z$ for a complex eigenvector, normality gives $z^*W=\lambda z^*$. Thus
\[
 0<\operatorname{Re}(z^*PUz)=\operatorname{Re}(\lambda)\,z^*D z .
\]
The symmetric part of $W$ is therefore positive definite. Its eigenvalues lie in $(0,1]$, so
\begin{equation}\label{eq:skew}
 W_{ii}>0,\qquad \|W+W^\top\|_F^2\le4\,\mathrm{tr}(W).
\end{equation}
This implication need only go one way.

Fix $\delta=2^{-15}$ and take $k\ge32$. A partial assignment specifies positions and the distinct rows placed there. On any subset of positions, once its row set is known, the number of admissible bijections is at most $f$ of its size. Indeed, take those rows and corresponding columns of the \emph{original} $U$ in a prescribed order. The assigned submatrix is a principal submatrix of $PU$ and has positive symmetric part. No compatibility of polar decompositions across dimensions is needed.

If at least $\delta k$ diagonal entries of $W$ are at least $\delta$, specify their positions. Each position has at most $\delta^{-2}$ possible rows of $V$, by unit column norm. Encode their choices and recurse on the rest. This costs at most $(2\delta^{-2})^k$ choices before recursion and leaves at most $(1-\delta)k$ positions.

Otherwise $\mathrm{tr}(W)\le2\delta k$. By \eqref{eq:skew}, at most $k/64$ rows have Euclidean norm of the corresponding row of $W+W^\top$ above $1/8$. Choose $L$ uniformly of size $\lfloor k/2\rfloor$. Since $\sum W_{ii}^2\le\mathrm{tr}(W)$,
\[
 \E_L\sum_{i\notin L}\|W_{i,L}\|_2^2
 \ge (1-2\delta)k/4.
\]
Rows of squared mass below $1/4$ contribute at most $(k+1)/8$ and the exceptional rows at most $k/64$. Hence some $L$ has at least $k/16$ other positions with squared mass at least $1/4$ and error norm at most $1/8$. Call this set $J$. Specify $L$, its assigned row set and $J$, at cost at most $8^k$. Encode the assignment on $L$ in at most $f(|L|)$ ways.

For $i\in J$ the vector $-W_{L,i}$ is now known. The inner product of the required row restricted to $L$ with this vector is at least $1/4-1/8=1/8$. Padding with zeros and using orthonormality of all rows of $V$ gives at most 64 possible rows by Bessel's inequality. Encode them and recurse on remaining positions. The two recursive sizes sum to at most $15k/16$. Combining the cases,
\[
 f(k)\le C_0^k\max_{i+j\le(1-\delta)k} f(i)f(j)
\]
for an absolute $C_0$. Induction gives $f(k)\le C^k$ by taking $C^\delta\ge C_0$ and covering small dimensions.

Finally let $J_0=\one\one^\top/k$, $H=I-J_0$ and $U=-HBH+J_0$. Permutations preserve constants and commute with $H$. Thus positivity of $PU$ is exactly the required tangent test. For a lower bound take a three-cycle permutation matrix $R$. Both $I+R^\top$ and $R(I+R^\top)=I+R$ have positive symmetric part. Independent block choices and leftover identity entries give $2^{\lfloor k/3\rfloor}$ assignments. Negate the matrix to get the tangent example.
\end{proof}

The pair test alone implies that two valid assignments cannot exchange the images of two positions. The more general reverse-free permutation families studied by \citet{cib} can have size $k^{k/2+O(k/\log k)}$. The exponential bound here uses the full quadratic inequality.

\subsection{A sufficient covering condition}\label{sec:cover}
By exchangeability, for any event $\mathcal A$ invariant under permuting the internal rows, Theorem \ref{th:polar} gives
\begin{equation}\label{eq:permprob}
 \P(\mathcal N_k\cap\mathcal A)\le (C^k/k!)\P(\mathcal A).
\end{equation}
In particular $\E S_k\le (Ce^2 n/k^2)^k$. This proves that the expected count above $D\sqrt n$ tends to zero for sufficiently large absolute $D$. This bound uses only the exchangeability of the rows, so it needs neither SE nor continuity of $F$. We made no attempt to optimize $D$, and the value given by the proof is far too large for numerical use.

Bounds on the support of an ESS go back to \citet{haigh89}, who adapted an argument of \citet{kingman88} for symmetric matrices. For independent entries with density $e^{-x}/\sqrt{\pi x}$, a scaled $\chi^2_1$ law, Haigh's Theorem 1 states that with high probability no ESS has support on $1.636\,n^{2/3}$ or more points. \citet[Theorem 3]{ks} proved that for every fixed $\zeta>0$, with high probability, no ESS has support size $n^{2/3+\zeta}$ or more for uniform payoffs, or $n^{0.8397+\zeta}$ or more for normal payoffs. For symmetric matrices with uniform entries, Kingman obtained the bound $2.49\sqrt n$, as reported by \citet{haigh89}. Also for symmetric matrices, \citet{pittel} proved that, with high probability, no local maximum of the quadratic form has more than $2.14\sqrt n$ positive components, for a class of smooth densities on $[0,1]$ with increasing hazard rate. For symmetric matrices with uniform entries, Haigh's Theorem 2 gives the order $\log n$, conditional on an estimate announced by Karlin, and he expected the same order without symmetry. The bound here has order $\sqrt n$ and holds for every continuous law of independent entries.

For $u\in[0,1]^k$ with $\max u_i=1$ define the upper halfspace, or cap,
\[
 A(u,s)=\{x:u\cdot x\ge s\},\qquad Q(u,s)=\P(X\in A(u,s))
\]
where here $X$ is a fresh iid row. A probability band is $q/2<Q(u,s)\le q$ for $q=1,1/2,1/4,\ldots$. We need only cover tuples of $k$ points jointly lying in a cap, not the cap itself.

\begin{lemma}[Covering condition]\label{lem:cover}
Suppose a constant $D_0$ has the following property. For each sufficiently large $k$ and each band there are at most $(\epsilon_k k)^k$ measurable sets of row probability at most $D_0q$ such that any $k$ points in one cap in the band belong together to one such set. Here $\epsilon_k\to0$ uniformly in $q$. Then the full count conclusion of Theorem \ref{th:main} holds for this SE law.
\end{lemma}
\begin{proof}
There is at most one candidate on a support passing strict tangent negativity and the internal equations, if any. Its normalized mixture is chosen from the internal rows. In the specified band the conditional outside probability is at most $\exp[-(n-k)q/2]$. Here $u\cdot X$ has a continuous law and $Q(u,s)>0$, since one coordinate of $u$ equals one and the upper endpoint is infinite. Membership of all internal rows in any fixed covering set is invariant under row permutation. For $k\le n/2$, the union bound and \eqref{eq:permprob} give
\[
 \E S_k\le \binom nk \frac{C^k}{k!}(\epsilon_k k)^k D_0^k
 \sum_{q} q^k e^{-nq/4}\le (C_1D_0\epsilon_k)^k .
\]
The dyadic estimate was proved in Section~\ref{sec:power}, and $k!\ge(k/e)^k$. For larger $k$ use \eqref{eq:permprob} alone. Summability and the fixed-size result finish the proof.
\end{proof}
A convenient way to produce each set is to choose a scalar score from a finite list and threshold it at upper probability $\min(1,D_0q)$. The score will have a continuous law because one coordinate enters unmodified. Thus a threshold achieving this probability covers all points above any higher threshold of probability at most $D_0q$ (take the lowest admissible threshold in a gap). Use the whole space for $D_0 q\ge1$.

\subsection{A family including the logarithmic left tail}
\begin{theorem}[Stretched exponential right tails]\label{th:witness}
Assume the continuous law has interval support with upper endpoint infinity, and
\[
 G(x)=c_+\exp(-x^\gamma)\quad\text{for all sufficiently large }x,
 \qquad 0<\gamma<1,\quad c_+>0.
\]
Suppose either $\E X^-<\infty$, or the negative part has, for large $y$, a density $f_-(y)$ satisfying
\begin{equation}\label{eq:envelope}
 y f_-(y)\le h(\log y)
\end{equation}
for a nonincreasing nonnegative integrable function $h$ on a positive half-line. Then the total-count conclusion of Theorem \ref{th:main} holds, with limiting Poisson mean $11/6$.
\end{theorem}
In particular the theorem covers the law with $G(t)=c_+e^{-\sqrt t}$ and $F(-t)=c_-/\log t$ for all sufficiently large $t$, for which $\E[(X^-)^r]=\infty$ for every $r>0$. Here $h(v)=c_-/v^2$ suffices. The central part of the law may be any continuous interpolation of full interval support. The law belongs to SE. For $c_+=1$ this is in HRW Section 5.1. In general (SE2) holds because $g(t)=t^\gamma-\log c_+$ for large $t$, so that $g(ct)-cg(t)\le(c-1)\log c_+$, which is at most $\epsilon$ for $c$ close to one. For (SE1), if $X^++Y^+>t$ then one variable exceeds $t-H$ or both exceed $H$. By $t^\gamma\le r^\gamma+\gamma y^\gamma$ for $r=\max(y,t-y)$, the second event, restricted to the smaller variable $y>H$, has probability at most $Ce^{-(1-\gamma)H^\gamma}G(t)$. Let $t\to\infty$ and then $H\to\infty$. The parameter tends to $11/6$ by rapid variation.

\begin{proof}
We give a cover as in Lemma \ref{lem:cover}. All constants below can depend on the law but not on the band, $k$ or the direction. Designate a coordinate of weight one as the anchor, indexed by 0, and leave it unchanged. The factor $k$ for choosing this coordinate is harmless. Assign all interior grid boundaries to the interval on their left, with the same rule on refinements.

\paragraph{Step 1. Large negative entries.}
For a fixed large $H$, only on values $X_j<-H$ round weights down to the lower endpoint of the final refined interval, to increase scores. We show there is a common partition of $[0,1]$ into $1+k\,o_H(1)$ intervals (up to integer rounding) such that this increases the fresh-row cap probability by at most a fixed factor. Here $o_H(1)\to0$ independently of $k$.

For this step smooth the anchor by adding an independent uniform $[0,1]$ variable in the probability calculation. Its survival $G_*$ satisfies $G(b)\le G_*(b)\le G(b-1)\le C G(b)$, and its density $f_*(b)=G(b-1)-G(b)$ satisfies $f_*(b)\le C G_*(b)$ for every real $b$. These bounds use the fixed-shift property at infinity. They hold after integrating over all other coordinates. We smooth the anchor only once.

Condition on all entries but the anchor and the coordinate being rounded. Let $b$ be the remaining threshold. The smoothed probability is at least $\P(X\ge0)G_*(b)$. The increase on replacing weight $u$ by $l\le u$ is
\[
 \int_l^u\int_{y>H} y f_*(b+w y)\,d\P_{X^-}(y)\,dw.
\]
Divided by $G_*(b)$ the inner integral is at most $C\E[X^-\one_{\{X^->H\}}]$ in the finite-mean case. Under \eqref{eq:envelope}, put $w=e^{-z}$ and change variables $r=wy$. The bound after including the differential $|dw|$ becomes
\[
 \frac{\int_{r>wH} h(\log(r/w))f_*(b+r)\,dr}{G_*(b)}\,dz
 \le \left[C h(\log H)e^{-z/2}+h(\max(\log H,z/2))\right]dz .
\]
Indeed split at $r=e^{-z/2}$ and use the hazard bound below that point and the survival integral above it. Its integral over $z\ge0$ tends to zero, since $v h(v)\to0$ for a decreasing integrable envelope. Thus in both cases we have a finite controlling measure on the weight interval with total mass tending to zero. Subdivide into pieces of mass at most $1/k$, absorbing the constant $1/\P(X\ge0)$ into the measure. Conditional probability ratios are then at most $1+1/k$ per coordinate. Multiplication, followed by removing the smoothing, costs at most $Ce$. This bound is independent of $H$.

\paragraph{Step 2. Bounded entries.}
Put $L=(\log k)^{4/\gamma}$. Refine the interval partition by a grid of mesh at most $k^{-3/4}$, and by the positive-tail grid in Step 3. For $-H\le X_j\le L$ use an independent randomized endpoint of the interval containing $u_j$, with mean $u_j$. Use the same chosen endpoint for that coordinate in all rows. For the time being leave $X_j>L$ unchanged.

For each of the $k$ given rows, the rounding error $Z$ from the bounded entries is a sum of independent centered terms with sum of squared ranges at most $(H+L)^2/\sqrt k=o(1)$ for fixed $H$. Hoeffding's inequality and a union bound show that all $k$ losses are at most one with probability $1-o(1)$. Also $\E_{\rm round}e^{|Z|}\le 2\exp((H+L)^2/(8\sqrt k))$ by the bounded-variable moment inequality.

For the fresh row integrate over the anchor last. The fixed-shift property implies
$G(b-z-1)\le C e^{|z|}G(b)$ for all $b,z$ by iteration. Thus the expected rounded probability at threshold $s-1$ is at most a constant times the probability after Step 1 at $s$. By Markov's inequality there exists an endpoint choice covering all $k$ given rows at $s-1$ and having probability at most $C Q(u,s)$. This constant is independent of $H$ for $k$ sufficiently large depending on $H$.

\paragraph{Step 3. Large positive entries.}
Round up to the interval's upper endpoint for $X_j>L$. We prove the final probability $Q'$ at $s-1$ is at most a constant times the probability $Q_0$ at the same threshold $s-1$ just before this rounding. We first record three estimates, uniform over every partial rounding described above, since coefficients lie in $[0,1]$ and nonanchor contributions are between zero and their input, with its sign preserved.

First, the probability of a successful fresh row with two raw entries exceeding $L$ is $o(Q')$ under the final rounding. For any given pair, keep also the anchor and condition on all remaining cells. The denominator is at least $cG(b)$ by taking the other retained cells nonnegative. For the numerator bound the remaining sum by the sum of at most three positive parts. Split according to the largest, and denote the other values by $y,z$ (pad by zero if needed). The largest must be at least $r=\max(y,z,b-y-z,0)$. Concavity gives
\[
 (b^+)^\gamma\le r^\gamma+\gamma(y^\gamma+z^\gamma),
\]
using $y,z\le r$. At least one of $y,z$ exceeds $L$. Integrating $C e^{-r^\gamma}$ against their laws costs at most $Ce^{-c L^\gamma}G(b)$, since $\E e^{d(X^+)^\gamma}<\infty$ for every $d<1$. Sum over pairs.

Second, for a nonanchor cell $x>L$ with final coefficient $w$, successes where
\[
 (1-w^\gamma)x^\gamma>(\log k)^2
\]
also cost $o(Q')$ in total. To check this, condition on the other cells except the anchor. If the positive part $y$ of the anchor is at least $x$, use the preceding two-large-entry estimate. Otherwise success requires $wx+y\ge b$. If $y>w x$, then $b\le 2y$ and $x\ge y$; this gives $x^\gamma+y^\gamma-b_+^\gamma\ge x^\gamma-(2^\gamma-1)y^\gamma\ge(2-2^\gamma)x^\gamma$. Here $b_+=\max(b,0)$.

In the complementary case $y\le wx$, one has
\[
 b_+^\gamma\le w^\gamma x^\gamma+\gamma y^\gamma
 \quad\text{when }y\le wx .
\]
For this last case condition on $y$ and bound the tail of the required $x$ using $x^\gamma\ge b_+^\gamma+(\log k)^2-\gamma y^\gamma$. For the preceding case $wx<y\le x$, condition on $x$ and use $y\ge (b-wx)^+$ as well as $y>w x$. At the infimum $y_0=\max(wx,b-wx,0)\le x$ the displayed excess $(2-2^\gamma)x^\gamma$ still holds. Integration against the exact upper-tail density for $x>L$ therefore costs at most $CG(b)e^{-cL^\gamma}$ in this case. In the case $y\le wx$ the cost is at most $CG(b)e^{-(\log k)^2}$, since $\E e^{\gamma(X^+)^\gamma}<\infty$. Both bounds allow a union over all $k$ coordinates.

Third, for $T=\max(s,0)$ the original $Q$ satisfies
\[
 \exp[-T^\gamma-Ck]\le Q\le \exp[-T^\gamma+Ck].
\]
For the lower bound require all nonanchor entries nonnegative. For the upper bound convolve positive parts, iterating the bounded ratio $\P(X^++Y^+\ge b)/G(b)$ for large $b$, with a larger constant for small $b$. This lower bound applies to $Q'$ too. Put $R=1+\log(1/q)$. Hence $|T^\gamma-R|\le C' k$.

\paragraph{The grid for Step 3.}
Write $d=(\log k)^2$. We only need to cover successes with one large nonanchor value $x>L$ and $(1-w^\gamma)x^\gamma\le d$. If $R\le k^2$, we can ignore $x^\gamma>k^4$ at total cost $o(Q')$ by the third estimate. Partition the variable $1-u^\gamma$ in $[0,1]$ using a first interval of length $k^{-4}$ at zero followed by a geometric grid of ratio $1+1/d$, truncating the last interval at one. For $w$ the rounded-up coefficient the grid gives
\[
 (w^\gamma-u^\gamma)x^\gamma\le 1
\]
on the retained successes. Indeed use either the first interval or the bound $(1-w^\gamma)x^\gamma/d$. Refining the grid preserves this estimate.

If $R>k^2$, all other entries are at most $L$ on the remaining event, so $x\ge s-1-kL$ and $x^\gamma\ge R/2$ for large $k$. Values $x^\gamma>2R$ are negligible by the lower bound. Partition $1-u^\gamma$ from zero to $3d/R$ at spacing at most $1/R$ and use one final interval from $3d/R$ to one. A successful rounded coefficient in that last interval fails the test $(1-w^\gamma)x^\gamma\le d$. On the other intervals $(w^\gamma-u^\gamma)x^\gamma\le 2$. In both regimes the grid size is $O(1+\log^3 k)$.

Thus $u^\gamma\ge1/2$ for the exceptional contributing cell on the retained successes. Change that cell from $x$ to $x'=wx/u$. It remains above $L$ and now gives exactly the same score before Step 3. On the variable $x^\gamma$ the law has density $c_+e^{-x^\gamma}$ with respect to $d(x^\gamma)$ there. Since $(x')^\gamma-x^\gamma\le4$ and the inverse Jacobian is $u^\gamma/w^\gamma\le1$, the cost of the change of variables is at most $e^4$. The images for different exceptional coordinates are disjoint since exactly one entry exceeds $L$. With no exceptional nonanchor entry there was no change. Thus $Q'\le (1+e^4)Q_0+o(Q')$.

The common refinement has at most $k\,o_H(1)+O(k^{3/4}+1+\log^3 k)$ intervals. The interval and one endpoint bit specify all three coefficient choices for each nonanchor coordinate. For each band, each score has the unchanged anchor, so we may eliminate the unknown threshold by the observation after Lemma \ref{lem:cover}. Including $k$ anchor choices and taking $H$ sufficiently slowly to infinity proves the covering condition. This completes the proof.
\end{proof}

\subsection{Power laws with a much heavier left tail}
\begin{proposition}[Regularly varying right tails]\label{prop:other}
Keep the assumptions of Theorem \ref{th:witness} on the support, continuity and negative part. Replace the formula for $G$ by regular variation of index $-\alpha<0$. Then the total-count conclusion holds with limiting parameter $\lambda(\alpha)$ from Section~\ref{sec:five}.
\end{proposition}
\begin{proof}
Regular variation implies (SE1) by the fixed-cutoff argument in Section~\ref{sec:single}. For (SE2) choose $c_0>1$ close enough to one that $\alpha\log c_0<\epsilon$. Then $g(ct)-g(t)\le g(c_0t)-g(t)<\epsilon$ eventually for $1<c<c_0$. Use the first two steps of Theorem \ref{th:witness}, now with $L=k^{1/8}$. Their estimates still apply since $(H+L)^2/\sqrt k\to0$ for fixed $H$, giving joint failure probability at most $2k\exp(-\Omega(k^{1/4}))$. The following replacement for Step 3 handles the large positive entries. As before let $Q'$ denote the final probability at $s-1$ after rounding up on $X_j>L$.

Take $0<a<\alpha<b_0$ and $B>1+3/a$. Use a first weight interval $[0,k^{-B}]$ followed by intervals of ratio at most $\exp(1/M)$, where
\[
 M=\lceil A(kG(L)+\log k)\rceil
\]
for a large fixed $A$. This costs $O(1+M\log k)=o(k)$ intervals by $G(L)=O(L^{-a})$. Use the common refinement in all steps. Classify weights by their original interval in this positive grid, regardless of refinement.

Except for probability $o(Q')$, fewer than $M$ nonanchor cells exceed $L$ on a successful row. Indeed fix $M$ such positions, leave also the anchor and condition on the rest with residual threshold $b$. The denominator is at least $p_0^M G(b)$ where $p_0=\P(X\ge0)>0$. A success requires one of the retained cells to be at least $b/(M+1)$ if $b>0$, leaving at least $M-1$ large nonanchor cells. For $b\le0$ use just the large cells. By the doubling bounds of Section~\ref{sec:regvar}, the resulting conditional ratio is at most
\[
 C (M+1)^{1+b_0} p_0^{-M} G(L)^{M-1}.
\]
This uses $G(b/(M+1))\le C (M+1)^{b_0}G(b)$ even when $b/(M+1)$ is small. Multiply by $(ek/M)^M$. Since $1/G(L)=O(L^{b_0})$, taking $A$ large gives $o(1)$.

For a nonanchor weight in the first interval, with rounded value $w\le k^{-B}$, discard successful rows having that entry $x\ge k^{B-1}$. With that entry and the anchor retained, the denominator is at least $p_0G(b)$. When $b>0$, either the anchor is at least $b/2$ or $wx\ge b/2$. For $b$ above a fixed positive constant the resulting ratio is bounded by
\[
 C\big(G(k^{B-1})+w^a\big)
\]
by the doubling bounds. For smaller $b$, use the first term alone with a larger constant. This is $o(1/k)$ uniformly. All first-interval gains on the remaining rows sum to at most one.

Among nonanchor entries above $L$ with weights outside the first interval, choose $j$ maximizing $u_j x_j$, breaking ties by the smallest index. If the set is empty make no change. Otherwise, the total gain from this entire set is at most
\[
 M(e^{1/M}-1) u_j x_j \le 2u_j x_j .
\]
Choose $0<c<3^{-\alpha}$. Regular variation gives $G(3x)\ge c G(x)$ for $x>L$ and large $k$. Change just the maximizing input to
\[
 x'_j=G^{-1}(cG(x_j))\ge3x_j .
\]
The quantile map is well defined by full interval support. It has probability cost at most $1/c$, by scaling the uniform survival quantile. The set above $L$ is preserved, and $j$ is still its selected maximizer among the eligible indices. Hence the images for different subsets and choices of $j$ are disjoint. The row now succeeds before positive rounding at threshold $s-2$. The ratio between probabilities at $s-2$ and $s-1$ is bounded by the anchor shift estimate. Consequently $Q'\le C'Q_0+o(Q')$, which finishes the same cover argument.
\end{proof}

For example a Pareto right tail of any positive index can be paired with $F(-t)=c_-/\log\log t$ for large $t$. In \eqref{eq:envelope} take $h(v)=c_-/(v(\log v)^2)$. Neither comparability of the tails nor a finite negative moment of any positive order is required. More generally, the two alternatives for the negative part in both results may be combined by splitting its measure on $y>H$ into a finite-first-moment submeasure and one satisfying \eqref{eq:envelope}. The two controlling measures in Step 1 then add.

In both results the bound $\sum_{k\ge4}\E S_k\to0$ gives the total variation statement by Markov's inequality.

\subsection{A negative tail without a density}
\begin{proposition}[Negative tails without a density]\label{prop:contraction}
In Theorem \ref{th:witness} and Proposition \ref{prop:other}, the assumption on the negative part can also be replaced by the following condition on $N(y)=\P(X<-y)$. For some $0<a<b$ and positive $c,C$, for $y$ sufficiently large and all $v\ge1$,
\[
 c v^{-b} N(y)\le N(vy)\le C v^{-a}N(y).
\]
In particular either of the two right tails may be paired with any regularly varying left tail of strictly negative index.
\end{proposition}
The hypothesis implies $\E[(X^-)^r]<\infty$ for $0<r<a$, so the conclusion is also contained in Theorem \ref{th:sparse}. The proof here is shorter and its negative grid does not depend on the band.
\begin{proof}
It suffices to replace the negative rounding argument. The bounded case is immediate from (A), so suppose $N(y)>0$. Write $Y=X^-$, let $L_-=k^{1/8}$, choose $0<d<\min(a,1)$, and define
\[
 \omega(y)=\min(1,y/L_-),\qquad
 M=\lceil 4(k\E\omega(Y)+\log k)\rceil .
\]
Since $\E Y^d<\infty$, we have $M=O(k^{1-d/8}+\log k)=o(k/\log k)$. Add a grid with first interval $[0,k^{-B}]$ for $B>1+3/a$ and subsequent ratios at most $\exp(1/(DM))$ with $D$ a large fixed constant. This uses $O(1+DM\log k)=o(k)$ intervals.

For each nonanchor negative input $-y$, with original coefficient $u$ and lower endpoint $l$ in the common refinement, use the score contribution
\[
 -u\min(y,L_-)-l(y-L_-)^+ .
\]
Keep positive contributions unchanged. This score is increasing in the raw inputs. Call the event of reaching $s$ with this score $E$. Except for probability $o(\P(E))$ on $E$,
\[
 \sum_{j\ne0}\omega(Y_j)\le M,\qquad \max_{j\ne0} Y_j< k^{B-1}.
\]
Indeed each failure event is decreasing in the inputs, so its conditional probability given $E$ is at most its unconditional probability by product association. This inequality follows by induction from the one-dimensional covariance inequality, conditioning on one variable at a time. Use a union bound for the maximum, and for the sum use exponential Markov with $\E e^{\omega}\le1+(e-1)\E\omega$.

On the remaining event, the total improvement from the first interval is at most one. For the nonanchor indices outside this interval set $v_j=u_jY_j$ and $T=\sum_j\omega(Y_j)v_j$, summing just over these indices. Their gain is at most $T/(DM)$ since $1-l_j/u_j\le1/(DM)$ and $(y-L_-)^+\le y\omega(y)$. If $T\le DM$ the original score is already at least $s-2$.

For $T>DM$ choose an index with $v_j\ge T/(2M)$ with probability proportional to $\omega(Y_j)v_j$ among these eligible indices. Their total weight is at least $T/2$ by the bound on $\sum\omega$. There are constants $A>1$ and $K>2$ such that for all sufficiently large $y$,
\[
 y/K\le y'=N^{-1}(A N(y))\le y/2.
\]
Indeed $N(y/2)\le 2^b N(y)/c$ while $N(y/K)\ge K^a N(y)/C$. Choose $A$ first and $K$ afterwards, then $D\ge4$ so large that $Y_j\ge v_j>D/2$ lies in this range. Change that one negative magnitude to $Y_j'$. The original score improves by at least $v_j/2\ge T/(4M)$, covering the gain outside the first interval. The changed row therefore meets the original threshold $s-2$.

The different images may overlap. To check their total cost, write primes for the changed variables, so $T'\le T$ and $\omega(Y_j')v'_j\ge K^{-2}\omega(Y_j)v_j$. The selection probability is bounded by
\[
 2\omega(Y_j)v_j/T\le 2K^2\omega(Y_j')v'_j/T'.
\]
For a fixed $j$, scaling the uniform tail quantile by $A$ gives pushforward density at most $1/A$ relative to the original law. Integrating the last bound in the image and summing over $j$ thus costs at most $2K^2/A$. The case without change costs at most one more. Applying the fixed shift bound at the anchor proves $\P(E)\le C' Q(u,s)$.

For bounded rounding, round $u$ on $-\min(y,L_-)$ even when $y>L_-$, leaving the $l$ term fixed. The squared range bound uses $(L_-+L)^2/\sqrt k$, which tends to zero at a polynomial rate in both cases. All subsequent positive estimates use only the sign and magnitude bounds on negative contributions. This completes the construction.
\end{proof}

\section{Unrestricted negative tails}\label{sec:unrestricted}

\subsection{Unrestricted negative tails for a range of common payoffs}
\begin{theorem}[Scores bounded below]\label{th:floor}
Under the standing continuity and interval support assumptions, suppose $G$ is regularly varying of index $-\alpha<0$, with no condition on the negative tail. Normalize the mixture by $\max_j u_j=1$ and denote the common internal score by $s$. For every fixed $A>0$, the expected number of ESS of sizes $k\ge4$ satisfying $s\ge-Ak$ tends to zero.
\end{theorem}
Thus in this right-tail class only scores with arbitrarily large $-s/k$ can obstruct the conclusion. All references to scores in this result use the indicated normalization.

\begin{proof}
We prove the cover of Lemma \ref{lem:cover} for the indicated caps. The proof of that lemma applies verbatim to a permutation-invariant restriction on the caps. It then bounds the expected number of ESS whose normalized cap meets the restriction. The positive and bounded rounding steps cited below do not use the assumption on the negative part. The positive and bounded rounding steps of Proposition \ref{prop:other} still work. We construct a new negative grid. Its choice depends on the cap, but the number of available grids per band is at most exponential in $k$.

Fix $H>1$ and an anchor as before. On $X_j<-H$ for nonanchor $j$ replace $u_j$ by $z_j\in[0,u_j]$. Write $S_z$ for this score on a fresh row, $Q_z=\P(S_z\ge s)$ and put
\[
 T=\max(1,\max_j u_j X_j^+),\quad W_z=S_z+T-s,\quad
 P_z=\P(W_z\ge0),\quad B_z=\P(S_z+UT\ge s)
\]
with $U$ independent uniform on $[0,1]$. The same function $T$ of the row works for every $z$. Uniformly in these choices,
\begin{equation}\label{eq:bonus}
 Q_z\le B_z\le P_z\le C Q_z .
\end{equation}
For bounded $T$ use the fixed shift estimate on the anchor. For larger $T$ at least triple the maximizing contribution by the survival quantile change of Proposition \ref{prop:other}, including the anchor if it wins. The maximizing label is preserved and the cost is bounded.

\paragraph{A list of $O(k)$ bins.}
Let $R_i=2^i$, $i=0,1,\ldots$. We restrict to a good event $E$ depending only on the original positive terms. We will have $\P(E^c,W_z\ge0)=o(P_z)$ uniformly. On $E$ and $W_z\ge0$ we will place $(T,W_z)$ into bins indexed by
\[
 R_i\le T<2R_i,\qquad m=\lfloor W_z/R_i\rfloor .
\]
The list used for the whole band is independent of $u,s,z$.

Restrict to $T\le G^{-1}(q/k^3)$, losing at most $q/k^2$ by a union bound, while $P_z\ge Q_u>q/2$. Also $2(k+1)R_i\ge s$ on success in bin $i$. Since $p_0^{k-1}G(s)\le Q_u\le q$, where $p_0=\P(X\ge0)$, keep only indices with
\[
 G(2(k+1)R_i)\le q p_0^{1-k},\qquad G(R_i)\ge q/k^3 .
\]
There are $O(k)$ such indices. Indeed between the smallest retained $2(k+1)R_i$ and the largest retained $R_i$ the ratio of the tails is at most $k^3p_0^{1-k}$. Iterating the eventual strict geometric decrease under doubling proves the claim, including $O(\log k)$ indices for the factor $2(k+1)$.

Write $V=\sum u_j X_j^+$. For $R_i\le k^D$, with fixed large $D$, require on $E$ that
\[
 V/R_i\le C_D(k R_i^{-d}+\log k),\qquad 0<d<\min(1,\alpha).
\]
To check the cost, condition on the signs and the negative values of nonanchor inputs, keeping the anchor free. Let $b$ be $s$ plus the total of their weighted negative magnitudes in $S_z$. Conditional success has probability at least $G(b)$. Success in this bin implies $b\le 2(k+1)R_i$, hence $G(b)$ is bounded below by an inverse polynomial. In this bin $V/R_i$ is at most the sum of variables $\min(2,X_j^+/R_i)$, independent under the stated conditioning before bin selection. Each has expectation $O(R_i^{-d})$ by the finite $d$th positive moment. Exponential Markov at one, using $e^x\le 1+4x$ on $[0,2]$, makes the cost smaller than any prescribed inverse polynomial for large $C_D$. This absorbs the denominator and the $O(\log k)$ bins.

For $R_i> k^D$ require $V\le3T$. Otherwise at least two entries exceed $k^{D-1}$ and the largest is at least $b/(k+1)$ since $W_z\ge0$. With the same conditioning, the cost summed over pairs is bounded by
\[
 C k^{2+b_0}G(k^{D-1})G(b)=o(G(b))
\]
by the doubling bounds for $b_0>\alpha$, choosing $D$ large. This treats all such scales at once.

Use the scale and $V$ restrictions just proved to define $E$. Since $W_z\le V+T+Ak$, the number of possible pairs $(i,m)$ is at most a constant times
\[
 k+\sum_{R_i\le k^D}(k R_i^{-d}+\log k)+
 \sum_{i\ge0} Ak/R_i=O_A(k).
\]
Use all nonnegative $m$ through these upper bounds at each scale, with two extra values at each upper end. Call this list $\mathcal I$.

\paragraph{A common measure for rounding down.}
Fix a prospective vector $z\le u$. At time $0\le t\le1$ independently choose in each nonanchor position its coefficient on $X_j<-H$ to be $z_j$ with probability $t$, and $u_j$ otherwise. Denote this random vector by $Z$. Set
\[
 \mu_{im}(z)=P_z^{-1}\int_0^1
 \P\big(R_i\le T<2R_i,\ mR_i\le W_Z<(m+1)R_i\big)\,dt .
\]
These probabilities include the independent random choices, with no restriction to $E$. They sum after integration and normalization to at most one, since $W_Z\le W_z$. Each $\mu_{im}$ is continuous by dominated convergence. Indeed $W_Z$ is strictly increasing in the unchanged atomless anchor given the other cells and choices, and $T$ is independent of $z$.

For $Y=X^-$ introduce measures on $[0,1]$ by
\[
 d\nu_{im}(w)=\E\left[\frac{Y}{R_i}
 \one_{\{Y>H,\ (m-4)R_i\le wY\le (m+1)R_i\}}\right]dw .
\]
Each has mass at most $5N(H)$ by integrating in $w$ first, even with infinite negative mean. Write $\nu_z=N(H)\,dw+\sum_{\mathcal I}\mu_{im}(z)\nu_{im}$, assuming $N(H)>0$ since (A) handles a finite lower endpoint. With $p_*=\P(0<X<1)>0$ we claim
\begin{equation}\label{eq:flow}
 B_z-B_u\le o(P_z)+
 \frac{P_z}{p_*}
 \sum_{j\ne0}\nu_z([z_j,u_j]).
\end{equation}
On $E^c$ use the preceding loss bound. On $E$ the smoothed probability conditional on the row and choices is $\min(1,\max(0,W_Z/T))$. Its expectation with the indicator of $E$ is polynomial in $t$. Differentiating gives the sum over $j$ of the differences obtained by forcing its coefficient first to $z_j$ and then to $u_j$, keeping the other choices random at $t$.

For each such difference integrate over $w\in[z_j,u_j]$ the expected value of
\[
 \one_E (Y_j/T)\one_{\{Y_j>H,\ 0<W_{Z,j=w}<T\}},
\]
where the subscript forces that coefficient to $w$. This follows from the piecewise linear conditional probability and Tonelli's theorem. For a contributing row replace $X_j=-y$ by any $e\in(0,1)$. This preserves $T$, increases $V$ by at most one and gives
\[
 W'_Z=W_{Z,j=w}+wy+u_j e .
\]
The new value is in a listed bin since it is at most $V+1+T+Ak$, within the extra allowance. Its bin $(i,m)$ forces $(m-4)R_i\le wy\le(m+1)R_i$. It is also independent of the choice in position $j$. Thus we may integrate over replacement inputs under the original law restricted to $(0,1)$, dividing by $p_*$. Bounding $1/T$ by $1/R_i$ and dropping the replacement restriction in the bin probability bounds the difference at time $t$ by
\[
 \frac1{p_*}\sum_{\mathcal I}
 \P((T,W_Z)\text{ in bin }(i,m))\,\nu_{im}([z_j,u_j]).
\]
The probability is independent of the integration variable $w$. This is why the coordinates are switched independently. Integrate over $t$ and sum in $j$ to get \eqref{eq:flow}.

\paragraph{Selecting the grid.}
Fix $\eta>0$ so small that $\eta C/p_*<1/4$ in \eqref{eq:bonus}. For each $z$ map coordinate $j$ to the smallest $l\in[0,u_j]$ satisfying $\nu_z([l,u_j])\le\eta/k$. The map on the box is continuous by atomlessness, the positive Lebesgue component and continuity of the finitely many weights. Brouwer gives a fixed point $z$. By \eqref{eq:flow} and \eqref{eq:bonus}, $B_z\le 2B_u$ for large $k$.

Round each $\mu_{im}(z)$ up to a multiple of $1/k$. The sum of the integer numerators is at most $k+|\mathcal I|$, so there are at most $e^{O_A(k)}$ lists by stars and bars. The resulting measure dominates $\nu_z$ and has mass $O_A(N(H))$. Partition by its mass at spacing $\eta/k$. Each rounded-down coefficient in this partition or any refinement is at least $z_j$ by minimality. Thus the fresh probability costs at most $2C Q_u$. There are $1+O_A(kN(H))$ intervals. Combine with the previous bounded and positive grids and let $H$ increase slowly. The exponential list count contributes just a constant to the $k$th root, so the cover suffices.
\end{proof}

\subsection{Stretched exponential right tails and arbitrary negative tails}
\begin{proposition}[Sizes up to a multiple of the logarithm]\label{prop:weifloor}
Theorem \ref{th:floor} also holds with the right tail of Theorem \ref{th:witness}. For either right tail and every fixed $B>0$,
\[
 \sum_{4\le k\le B\log n}\E S_k\longrightarrow0
\]
without any left-tail restriction.
\end{proposition}
\begin{proof}
For the stretched exponential define $t_*=\max_i u_i X_i^+$ and use
\[
 T=\max(1,\max_i u_i (X_i^+)^{1-\gamma}).
\]
Keep the notation of Theorem \ref{th:floor}. We have $T\le\max(1,t_*^{1-\gamma})$. The comparison \eqref{eq:bonus} holds. For large $T$, increase the input $x$ attaining $T$ to $(x^\gamma+1)^{1/\gamma}$. Its contribution grows by at least $u_i x^{1-\gamma}=T$ by convexity, the chosen index is preserved, and the probability cost is $e$. For bounded $T$ use the anchor shift.

We need a list $\mathcal I$ of $O_A(k)$ bins as before, now allowing
\begin{equation}\label{eq:outsidebins}
 \P(W_z\ge0,\ (T,W_z)\text{ outside the list})=o(P_z/k)
\end{equation}
uniformly in $z$. This suffices in the proof of \eqref{eq:flow}. Indeed integrate the switched differences without $E$. After replacing $-y$ by $e\in(0,1)$ the scale $T$ is unchanged and $W'_Z\ge0$. Include all bins from zero to the chosen maximum at each retained scale. If the replacement fails the bin test it also fails at the final vector $z$ since $W'_z\ge W'_Z$. The latter failure event depends only on the replacement and other inputs. For fixed $y$ and these other inputs the integral of
\[
 (y/T)\one_{\{0<W_{Z,j=w}<T\}}
\]
over $w$ is at most one, by linearity in $w$. Thus the failed replacements together cost at most $k/p_*$ times the left side of \eqref{eq:outsidebins}, uniformly in the switching time. All listed terms are unchanged. This gives \eqref{eq:flow} and the same fixed point argument.

To construct the bins, condition as in Theorem \ref{th:floor} on the signs and negative inputs off the anchor. Again success has conditional probability at least $G(b)$, where $b$ is $s$ plus the nonanchor negative loss. Write $V=\sum u_i X_i^+$, so $W_z\le V+T-b$. Each positive contribution $Y=u_i X_i^+$, including the positive part of the free anchor, has tail bounded by $C e^{-y^\gamma}$, and for $r\ge1$ and $\gamma<\theta<1$,
\[
 \E[e^{hY}\one_{\{Y\le r\}}]\le 1+C_\theta h,\qquad h=\theta r^{\gamma-1}.
\]
Indeed $hY\le\theta Y^\gamma$ on the indicated range and $\E[Y e^{\theta Y^\gamma}]$ is uniformly bounded.

On $t_*\le k$ the event $W_z>C_1k$ implies $V>b+(C_1-1)k$. Exponential Markov with $r=k$ bounds the ratio to $G(b)$ by
\[
 C\exp\{b_+^\gamma-h b-(C_1-1-C_\theta)hk\}.
\]
Here $b\ge-Ak$, so $b_+^\gamma-hb\le C_A k^\gamma$ by scaling. Taking $C_1$ large makes this $o(k^{-3})$.

On $t_*>k$, condition further on the maximizing input's value by integrating over candidate indices $j$ and restricting all other contributions to be no larger. Write $r=u_j X_j^+>k$. We can discard $r^\gamma>b_+^\gamma+10\log k$ at conditional cost $O(k^{-9})G(b)$ in total. On the remainder $b>0$ for large $k$. For each $j$ the integration density with respect to $d(r^\gamma)$ is at most
\[
 C u_j^{-\gamma}\exp(-r^\gamma/u_j^\gamma)\le C e^{-r^\gamma}.
\]
Zero weights do not contribute. If $u_j<1/2$ an additional factor $C e^{-c r^\gamma}$ is available. For $W_z>C_2 k+C_3 r^{1-\gamma}\log k$, the other contributions must sum to at least
\[
 b-r+C_2 k+(C_3\log k-1)r^{1-\gamma}.
\]
Use the truncated exponential estimate on these other independent terms with $h=\theta r^{\gamma-1}$.

After multiplication by the density and division by $G(b)$, the bound per unit of $r^\gamma$ is
\[
 C\exp\{b^\gamma-r^\gamma-h(b-r)
 -(C_2-C_\theta)hk-\theta(C_3\log k-1)\}.
\]
When $r\le b$, concavity gives $b^\gamma-r^\gamma\le\gamma r^{\gamma-1}(b-r)$, so the first three terms are at most $-(\theta/\gamma-1)(b^\gamma-r^\gamma)$. This integrates with bounded cost. When $r>b$, the interval has length at most $10\log k$ in $r^\gamma$, and $h(r-b)\le(\theta/\gamma)(r^\gamma-b^\gamma)$. Thus with $C_2,C_3$ sufficiently large the total ratio after summing over $j$ is $o(k^{-3})$.

We next bound successes with $r>Dk$ for a large constant $D$ and maximizing weight $u_j<1/2$. To see this, repeat the same calculation with threshold $W_z>0$ instead of $C_2 k+C_3r^{1-\gamma}\log k$, using the additional exponential factor for small weights. The positive error $C_\theta hk$ may be of order $k^\gamma$ when $r$ is near $k$. For $r>Dk$, choose $D$ so large that $C_\theta hk\le c r^\gamma/2$ there. For $r\le Dk$ the preceding bound already gives $W_z=O_A(k)$ outside the stated exceptions. For $r>Dk$ with $u_j\ge1/2$, $T\ge 2^{-\gamma}r^{1-\gamma}$. Consequently it suffices to retain
\[
 0\le m\le C_A(k/R_i+\log k)
\]
on each relevant scale.

Finally, write $R=1+\log(1/q)$. As in Theorem \ref{th:witness}, $|s_+^\gamma-R|\le Ck$. Discard $t_*^\gamma>R+10\log k$ at cost $o(q/k)$ by a union bound. If $R\le k^2$ this leaves only $O(\log k)$ scales. If $R>k^2$, success requires $t_*\ge s/(k+1)$ for large $k$, so $t_*>Dk$ and the retained $T$ is between constant multiples of $(R^{1/\gamma}/k)^{1-\gamma}$ and $R^{(1-\gamma)/\gamma}$. Again there are $O(\log k)$ scales. Summing the displayed bin counts proves \eqref{eq:outsidebins}.

For the last assertion choose $A$ so large that $\P(X>-A)>e^{-1/(2B)}$. If $s<-Ak$, an outside row with every input above $-A$ beats the support. For $k\le B\log n$ its probability is at least $n^{-1/2}$. Hence the expected omitted count is at most $n^{B\log n+1}e^{-\sqrt n/2}=o(1)$. The remaining scores have just been handled.
\end{proof}

\subsection{Arbitrary concentrations with a fractional moment}
\begin{theorem}[Fractional moments]\label{th:sparse}
For either right tail in Proposition \ref{prop:weifloor}, the full total-count conclusion holds if $\E[(X^-)^r]<\infty$ for \emph{some} $r>0$. More generally it suffices that there be $a_k\ge1$ with
\begin{equation}\label{eq:quant}
 k N(a_k)\le 1/2,\qquad N(k^{1/8})\log(k+a_k)=O(1).
\end{equation}
No density or lower bound on the negative tail is required.
\end{theorem}
\begin{proof}
In the moment case take $a_k=k^B$ with $Br>1$ for all large $k$, using Markov's inequality. Under \eqref{eq:quant} we can restrict to $s\ge-ka_k$. Otherwise an outside row beats the common score with probability at least $1-kN(a_k)\ge1/2$. For $k\le D\sqrt n$ even summing $\binom nk 2^{-(n-k)}$ gives $o(1)$, and larger sizes are covered by Theorem \ref{th:polar}. Each fixed size is covered by Lemma \ref{lem:fixed}. It remains to treat $s\ge-ka_k$ for all sufficiently large $k$, and the cover below does this without any further division of the range of $k$.

Set $H=k^{1/8}$ and $\delta=N(H)$. The bounded rounding steps work unchanged, since $(H+L)^2/\sqrt k$ still tends to zero at a polynomial rate. Repeat Theorem \ref{th:floor} or Proposition \ref{prop:weifloor} through the Brouwer fixed point, with $A=a_k$. For the regularly varying case only the number of surplus bins changes, now $O(k(1+a_k))$ by summing $ka_k/R_i$. For the stretched exponential case replace the cutoff $C_1 k$ for $t_*\le k$ by $(C_1+a_k)k$. In the exponential estimate $b\ge-ka_k$ and $-hb$ for $b<0$ is offset by the new term $-ha_k k$. For $t_*>k$ the retained contributions require $b>0$ independently of $a_k$. Hence we may enlarge each scale's upper bin index by $\lceil ka_k/R_i\rceil$ there as well. The scale bounds use only $s_+$ and the band. In both cases $|\mathcal I|\le C k(1+a_k)$ with uniform constants.

The original enumeration of all rounded lists can be too expensive. Instead we approximate their cumulative sums. Write $\mu_{im}=\mu_{im}(z)$ at the fixed point. The only accuracy needed is uniform control of integrals of the resulting measure over weight intervals.

Introduce a subprobability measure $\sigma$ on the positive line. For each $(i,m)$ give mass $\mu_{im}$ to the uniform distribution on
\[
 [(m-4)R_i,(m+1)R_i]
\]
and discard the part at nonpositive arguments. Changing variables $r=wy$ shows that for every interval $J\subset[0,1]$
\[
 \nu_z(J)=\delta |J|+5\int_{y>H}\sigma(yJ)\,d\P_Y(y).
\]
The important point is that a single one-dimensional measure works simultaneously at every scale.

If $\delta=0$ use (A). Otherwise put $L_0=\lfloor 80 k\delta/\eta\rfloor$, where $\eta$ is the fixed constant in the choice of the negative grid. When $L_0=0$ take $\widehat\sigma=0$. Otherwise subdivide each original uniform interval into $L_0$ equal pieces, pool all endpoints and include zero. Between consecutive positive grid points, counting zero as a possible left endpoint, each component places at most $\mu_{im}/L_0$ of its original mass, hence $\sigma$ places at most $1/L_0$ there. Round its cumulative values at the grid points down to multiples of $1/L_0$ and place successive increments at the right endpoints. The resulting $\widehat\sigma$ has at most $L_0$ atoms, counted with repetitions. Its cumulative distribution differs by at most $2/L_0$ everywhere. Thus for every interval $I$ the mass error is at most $4/L_0$, including endpoint conventions by one-sided limits.

Form $\widehat\nu$ by the same formula as $\nu_z$ with $\widehat\sigma$ in place of $\sigma$. For $L_0\ge1$ the interval error is at most $20\delta/L_0$. This is at most $\eta/(2k)$ since $L_0\ge40k\delta/\eta$ whenever $L_0\ge1$. If $L_0=0$ the error is at most $5\delta<\eta/(2k)$. The measure $\widehat\nu$ is atomless since $Y$ has no positive atoms and every selected endpoint is positive. Partition by its mass at spacing $\eta/(2k)$. Each interval has true mass at most $\eta/k$, so the same fixed point comparison works. There are $1+O(k\delta)$ intervals.

With the convention of one choice for $L_0=0$, the logarithm of the number of lists is bounded by
\[
 L_0\log(2+C|\mathcal I|(1+L_0))=O(k)
\]
by \eqref{eq:quant}. This restores the required cover and proves the theorem.
\end{proof}

\subsection{An integral criterion for the outstanding range}\label{sec:integral}
Draw an internal matrix $B$ of size $k$ and let $J_k$ indicate that the tangent test holds and $Bp=v\one$ has a positive unit-sum solution. In that case put
\[
 U_k(B)=\P\bigg(\sum_j p_j X_j>v\ \bigg|\ B\bigg)
\]
for iid fresh $X_j$. Otherwise put $U_k=1$. Take $b_n=\lceil D\sqrt n\rceil$ for $D$ as in Section~\ref{sec:cover}. Define
\[
 R_{K,n}=\sum_{k=K+1}^{b_n-1}
 \binom nk \E\big[J_k(1-U_k)^{n-k}\big].
\]
This uses strict outside comparisons since each new score is atomless. By independence and uniqueness it is exactly the expected count from these sizes. Thus for every fixed $K\ge3$ in the full SE class,
\begin{align*}
 \E S&=\lambda_n+R_{K,n}+o(1),\\
 d_{\TV}(\mathcal L(S),\Poi(\lambda_n))&\le \min(1,R_{K,n})+o(1),\\
 \P(S>0)&\ge 1-e^{-\lambda_n}-o(1).
\end{align*}
These follow by Theorem \ref{th:polar}, the fixed-support result and coupling by omission of larger supports. Hence $R_{K,n}\to0$ is necessary and sufficient for the combined conclusion of matching means and total variation approximation. Convergence in law alone need not imply matching means.

\subsection{A limitation of the uniform estimate}
Under either right tail in Proposition \ref{prop:weifloor}, one can further restrict $R_{K,n}$ to $k>B\log n$ and $s<-Ak$ for any fixed $A,B>0$, up to $o(1)$. The logarithmic example is covered in full. For a different test, give $X^-$ mass $c/j^2$ uniform on each interval $[y_j,y_j+\tau]$, $y_j=\exp(j^3)$, $j\ge2$, with $c,\tau>0$ small. Add an everywhere positive background on the negative half-line and join to a stretched exponential right tail, with total mass one. This is an SE law by the same upper-tail argument as in Theorem \ref{th:witness}. No envelope \eqref{eq:envelope} exists. Here $N(t)\ge c_1(\log t)^{-1/3}$, so \eqref{eq:quant} also fails.

In fact, choose $b_0$ such that $f_*$ is bounded below by $c_0>0$ on $[b_0,b_0+\tau]$, using continuity and taking $\tau$ small. At any $0<w\le1$, set $b=b_0-wy_j$. The inner integral of Step 1 divided by $G_*(b)$ is at least $c c_0 y_j/j^2$ for $y_j>H$. Thus its supremum over $b$ is infinite at every weight. A finite common majorant of that derivative is impossible. The actual residual threshold in a game need not track these worst cases. This example supplies no lower bound on $R_{K,n}$.

For unrestricted negative tails the conclusion $R_{K,n}\to0$ remains open here. A counterexample to the expectation assertion alone would also require separate analysis of convergence in law.

\section{A bounded law with oscillating two-point counts}\label{sec:block}
This section is independent of the heavy-tail proof. Write $\mu_n=\E S_2$. HRW, Section 6(e), conjecture that $\mu_n\to\infty$ for bounded-support distributions whose tail $G$ is not log-concave. HRW, Proposition 9, gives $2\mu_n=\E V_n$, where $V_n$ counts edges with strictly positive outward normal in the convex hull of $n$ iid pairs with independent $F$ coordinates. Equivalently, $V_n+1$ counts distinct maximizers exposed by strictly positive linear objectives as the slope varies, taking unique maximizers only. There are almost surely no ties in a coordinate or collinear triples. This identity concerns means only. Indeed, in two specified columns a tie of the two corresponding rows above all others gives a positive-normal edge. Of the two equally likely orders of its endpoints, exactly one makes each pure action perform better against the other, giving strict tangent negativity. Sum over column pairs and use exchangeability of row pairs.

\begin{theorem}[Oscillation with bounded support]\label{th:block}
There is a single absolutely continuous distribution of full support $[0,1]$ and two increasing interlaced subsequences along which, respectively,
\[
 \mu_n\longrightarrow 3/2,\qquad \mu_n=\Theta(\log n).
\]
On the first subsequence $S_2$ converges in total variation to $\Poi(3/2)$, and on the second $S_2/\mu_n\to1$ in probability. Every finite $b\ge3/2$ is a subsequential limit. In particular the divergence prediction in HRW Section 6(e) is false and the oscillation proposed in Section 6(d) occurs even with bounded support.
\end{theorem}
\begin{proof}
Build a probability measure on adjacent intervals from left to right. Initially the left endpoint $a$ is zero and remaining mass $W$ is one. Each stage uses a new integer $n$ larger than all previously chosen integers. If $D$ bounds the density already constructed (initially zero), take the least integer $n\ge 100$ exceeding the previous choice such that
\[
 n>D+1,\quad W\ge 2n^{-1/4},\qquad \exp(-n^8)<(1-a)/2 .
\]
Allocate mass $q=W-n^{-6}$ to $[a,a+w]$, according to the conditional law below. Continue with $a+w$ as endpoint and $n^{-6}$ as remaining mass. Each finite stage has bounded density, however large. Even stages halve the remaining length, so the intervals cover $[0,1)$ up to endpoints and the masses sum to one. All conditional densities are positive on their interval interiors. Among $2n$ coordinates at this stage the chance of seeing any later interval is at most $2n^{-5}$.

\paragraph{Odd stages. Four exposed points.}
Use $w=\exp(-n^8)$. Given that a coordinate belongs to this interval (call it active), it equals
\[
 a+w R(U),\qquad R(u)=\frac{\exp(n^6u)-1}{\exp(n^6)-1},\quad U\sim\mathrm{Unif}(0,1).
\]
All draws are independent. Let $\Delta=n^{-6}$. Except on an event of probability $O(n^{-3})$, no later coordinate occurs, all old coordinates are below $a-\Delta$, and all active uniforms exceed $n^{-5}$ and differ pairwise by at least $n^{-5}$. Indeed the respective bounds are $2n^{-5},2nD\Delta$ and $O(n^2 n^{-5})$. Also require at least $nq^2/2$ doubly active points. Its failure probability is $\le\exp(-nq^2/8)$ by the binomial bound and $nq^2\ge\sqrt n$.

On this event the smaller of any two active excesses over $a$ is at most $e^{-n}$ times the larger. Each excess is at least $w e^{-2n^6}$. Let $X,Y$ be the global maximizers of the first and second coordinate, and $B,C$ the corresponding maximizers among doubly active points. We verify that the exposed set is exactly $\{X,Y,B,C\}$ with coincidences allowed.

\begin{enumerate}
\item Both global maxima are exposed by near-axis directions. To expose $B$, maximize $x+\tau y$ with $\tau=e^{-3n^6}$. Within the doubly active set the first-coordinate gap is at least $(1-e^{-n})w e^{-2n^6}$, greater than $\tau w$. A point with old second coordinate loses at least $\tau\Delta>w$ in the second term relative to $B$ and can gain at most $w$ in the first. A point with old first coordinate loses at least $\Delta>\tau w$. Exchange coordinates for $C$.
\item Every other doubly active point is strictly dominated in both coordinates by $(B+C)/2$, by separation of the active excesses. A point with both coordinates old is dominated by $B$.
\item A point with only its first coordinate active, other than $X$, is dominated by $(1-2e^{-n})B+2e^{-n}X$. Its first-coordinate excess is at most $e^{-n}(X_1-a)$, and the combination's second coordinate is at least $a-2e^{-n}>a-\Delta$. The reversed argument uses $C,Y$.
\end{enumerate}

The probability that $X$ or $Y$ is doubly active is at most $2q$ by coordinate independence. Given the active labels in both coordinates and $m$ doubly active points, the chance $B=C$ is $1/m$ for $m>0$. As $q\to0$ and $nq^2\to\infty$, four distinct exposed points occur with probability tending to one. On the good event there are at most four, and on its complement there are at most $n$. Hence $\E V_n\to3$.

\paragraph{Even stages. Many exposed points.}
Use $w=(1-a)/2$ and a uniform conditional law. In units of $w$ let $s,t$ denote the two deficits below $a+w$. Conditional on no later coordinates, sample points are independent with constant density $(q/(1-n^{-6}))^2$ on the deficit square $[0,1]^2$. Put $N=n(q/(1-n^{-6}))^2\ge\sqrt n$. For $u=4^{-j}$, $j\ge1$, set $v=1/(Nu)$ and keep choices with $v\le1/4$. There are $\Omega(\log n)$ such choices.

For each choice require exactly one point in $[u/2,u]\times[v/2,v]$ and no other point in $[0,2u]\times[0,2v]$. The conditional probability is
\[
 \frac14(1-4/n)^{n-1},
\]
bounded away from zero. This point uniquely minimizes $s/u+t/v$ since all competitors have score above two. The smaller boxes are disjoint, so linearity of expectation gives $\E V_n=\Omega(\log n)$. In the opposite direction every exposed maximizer is a coordinatewise record. Sorting by decreasing first coordinate leaves independent second coordinates, giving expected record count $H_n=\sum_{i\le n}1/i$. Thus $\E V_n=O(\log n)$.

Finally, couple consecutive samples by adding one point. The exposed vertex count increases by at most one, and only if that point is a record, of probability $H_{n+1}/(n+1)$ by exchangeability. Thus $\mu_{n+1}-\mu_n\le H_{n+1}/(2(n+1))$. First upcrossings between odd and even stages approach each prescribed level above $3/2$. HRW Proposition 12 implies that this law cannot have a log-concave tail, since that would force divergence.

\paragraph{Distributional oscillation.}
At an odd stage retain each two-column ESS indicator only on the good event with four distinct exposed candidates. The expected number lost is $o(1)$ by the same row symmetry as in Proposition 9 of HRW, since the expected edge count off this event is $o(1)$. Each retained indicator has mean $O(n^{-2})$ and depends only on its two columns. For two overlapping pairs $(i,j),(i,k)$ list the common column first. For stability, row $i$ must be the endpoint with lower first coordinate in both edges. Thus in each pair it belongs to $\{B,C,Y\}$. The probability of this necessary event with the good restrictions is at most $3/n$ by row symmetry. Conditional on column $i$ it is at most $q+1/n$, since $B,C$ require the other coordinate active and $Y$ maximizes the other column. The two events are conditionally independent. By simultaneous row permutations fixing $i$, the probability cost of the other two required endpoints being $j,k$ is at most $9/[(n-1)(n-2)]$ given the necessary events, allowing up to three choices per pair. Thus each joint probability is $o(n^{-3})$. The dependency-neighborhood estimate of HRW Theorem 8 now gives total variation convergence to $\Poi(3/2)$ since both error sums vanish. On even stages HRW Theorem 13 gives a Poisson approximation at diverging mean, so $S_2/\mu_n\to1$ in probability.
\end{proof}

\section{Numerical checks}\label{sec:numerical}
\begin{figure}[ht]
\centering
\includegraphics[width=.97\linewidth]{limits.pdf}
\caption{Solid curves evaluate \eqref{eq:int}. Dashes mark the HRW predictions. Dots mark $\alpha=1/2$. The curves are limiting quantities for Theorem \ref{th:main}.}\label{fig:limits}
\end{figure}

Figure~\ref{fig:limits} shows the two limits in the Pareto family. In this family, at $\alpha=1$ the limiting three-point mean is $0.17914$ and the limiting existence probability is $0.81347$. The index limit as $\alpha$ grows is taken after the large-game limit at each fixed index.

\subsection{Interpreting the simulations}
The script \prog{code/moving.py} simulates maxima directly by quantile inversion. The alternating example uses block midpoints on the log scale. Using log survival probabilities avoids constructing matrices with astronomically large dimensions. These simulations evaluate the triangle probability $p_n$ and compare it with \eqref{eq:int}. They do not test the approximation of $S_3$. The separate finite-game test below evaluates actual ESS inequalities.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Block & $\log n$ (approx.) & Estimated $p_n/3$ & Monte Carlo standard error\\
\midrule
2 & 9.5 & 0.182668 & 0.000262\\
3 & 19.0 & 0.288596 & 0.000180\\
6 & 63.5 & 0.179153 & 0.000263\\
7 & 85.0 & 0.288597 & 0.000180\\
\bottomrule
\end{tabular}
\end{center}
For each column, $F(W)$ has the same law as $\exp(-E/n)$ with $E$ a unit exponential. The code uses 400,000 independent triples and the same random draws across rows of the table. The two predicted subsequential parameters for the three-point count are $0.179141$ and $0.288555$, rounded to six places.

\subsection{A check using all possible invading actions}
For a designated triple in a Pareto game, simulate the $n-3$ outside rows in the three relevant columns. In this positive-payoff model let $M_j$ be the outside maximum in column $j$. Each internal row must exceed the threshold $M_j/3$ in some column $j$, ignoring ties of probability zero. Conditional on the outside sample, put
\[
 h_j=G(M_j/3),\qquad b=1-\prod_{j=1}^3(1-h_j).
\]
Simulate the three internal rows independently conditional on this event. In each row choose the first crossing $j$ with probabilities $h_j\prod_{\ell<j}(1-h_\ell)/b$, then draw from the corresponding truncated laws up to $j$ and the original law thereafter. Apply \eqref{eq:ess} to the full triple, using the strict outside test. With $J$ the indicator that the test passes, the statistic $\binom n3 b^3J$ is unbiased for $\E S_3$ in exact arithmetic. Indeed conditional sampling multiplies the original density on the necessary event by $b^{-3}$, and exchangeability accounts for all triples. For continuous Pareto entries the internal matrix is nonsingular and outside ties are null almost surely.

\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Actions & Trials & Estimated $\E S_3$ & Monte Carlo standard error\\
\midrule
20 & 240,000 & 0.05858 & 0.00519\\
200 & 160,000 & 0.07527 & 0.01015\\
2,000 & 80,000 & 0.08060 & 0.01431\\
\bottomrule
\end{tabular}
\end{center}
These are floating-point checks for $\alpha=1/2$ from \prog{code/finite.py}. Errors measure sampling variation only. The proof uses no simulation. Separately, \prog{code/replicate.py} evaluates \eqref{eq:int}, tests 4,096 integer three-cycles by rational arithmetic and checks a finite analogue of the separated convex hull construction.

\subsection{Checking the two extreme parameters}
The script \prog{code/intervals.py} evaluates the midpoint sequence from Theorem \ref{th:interval} for $a=0$, $b=\infty$. It uses 300,000 independent triples of exponential draws and computes the marks on a logarithmic scale. For blocks 7 and 8 the estimates of $p_n$ are 0.02826 and 0.99997. For blocks 63 and 64 they are 0.00031 and 1.00000. The latter value means all simulated triples passed. It does not assert a zero failure probability at a finite sample size.

\subsection{Assignment checks}
The script \prog{code/assignments.py} tests row permutations by exact integer elimination. It compares the tangent test with the projected full-space test and checks the lower-bound blocks in Theorem \ref{th:polar}. The script \prog{code/tailgrid.py} checks the two positive grid regimes and the integrated logarithmic envelope. The script \prog{code/switching.py} checks 2,560 instances of the integrated differences and replacement windows by rational arithmetic. The script \prog{code/compression.py} checks the cumulative rounding error and the interval identity in Theorem \ref{th:sparse} for one rational mixture.

\section{Comparison with prior work}\label{sec:prior}
The ingredients have several distinct antecedents. HRW proved the two-point laws, the convex hull identity and the Poisson approximation used in the bounded example. Navon identified a permutation structure and treated fixed larger supports with symmetric payoff laws and conjectured that the three-point mean ranges over $[0,1/3]$. \citet{haigh90} compared uniform and exponential payoffs, which lie outside SE. For supports of size three in large games he reported simulations of the position of the ESS in the simplex and gave no limit for their number. From simulations with uniform, normal and exponential payoffs, \citet[p.~246]{haigh88} had conjectured that for a wide range of payoff laws the mean number of three-point ESS is asymptotically $O(n^{1/4}\log n)$. In the heavy-tailed class SE the three-point parameter is $p_n/3$, which is at most $1/3$ for every $n$. \citet[p.~170]{haigh89} had suggested, without proof, a Poisson limit for the number of ESS of each fixed support size. Theorem~\ref{th:main} proves the Poisson approximation in SE. The deterministic hypercycle criterion predates those papers. The results put forward here concern the random marking probability and its full interval of possible limit sets, the bounds summed over growing supports, and the oscillation construction for independent coordinates. \citet{dev} gave an earlier oscillation construction for radially symmetric samples, a different dependence structure, by a mixture over stages with rapidly growing sample sizes. HRW, Section 6(d), suggested obtaining other limit points of $\mu_n$ by gluing tails. The construction here also proceeds by stages. The present construction uses iid coordinates and a fixed interval support.

The new assignment bound controls all stable permutations of a given matrix. This is a more restrictive class than the reverse-free families of \citet{cib}. The main unresolved issue is whether intermediate supports alter the total count in SE when the left tail is unrestricted. A fixed universal parameter has already been excluded, even on a positive half-line. A Poisson approximation with the varying parameter $\lambda_n$ for the entire class would be a stronger statement than we have proved.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of \AIsystems, along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the statements, their proofs, the programs and the text were obtained with these systems. The theorems are proved by written arguments. The programs in the folder \prog{code} are numerical illustrations and finite checks and are not part of any proof.
The programs were run again for Version 1.0, and all eight reproduced their saved text outputs. A separate check of the whole text, part by part, led to reasons written out in several proofs and to fuller credit to earlier work.
The author is responsible for the content
and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the results:} All numbered statements, from Theorem~\ref{th:main} to Theorem~\ref{th:block}, are proved in this text by written arguments. The proofs use standard facts and, where they are cited, published results. Lemma~\ref{lem:rank} uses the sign bound for low-rank matrices in \citet[Section 3]{warren}. Theorem~\ref{th:block} uses Theorem 8, Proposition 9, Proposition 12 and Theorem 13 of \citet{hrw}. The numbers in Section~\ref{sec:numerical} are floating-point computations or simulations, except where the text says that the arithmetic is exact.

\textbf{What remains open:} For payoff laws in the class SE outside the hypotheses of Theorem~\ref{th:main} it is open whether supports of growing size change the total count, that is, whether $R_{K,n}\to0$ in Section~\ref{sec:integral}.

\textbf{Programs and saved outputs:} {\sloppy The folder \prog{code} of the repository named on the first page holds eight programs with their saved outputs: \prog{replicate.py}, \prog{moving.py}, \prog{intervals.py}, \prog{finite.py}, \prog{assignments.py}, \prog{tailgrid.py}, \prog{switching.py} and \prog{compression.py}. The program \prog{check.py} runs all eight and compares their outputs with the saved ones. They need Python~3 with NumPy, SciPy and Matplotlib.\par}

\textbf{Changes from version 1.0:} Credits to Haigh (1988, 1989) and to Kontogiannis and Spirakis (2009) are now given from the papers themselves; Haigh's earlier suggestion of a Poisson limit and his conjecture on three-point strategies are added. No result, statement or proof has changed.

{\sloppy}
\end{document}